\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathrsfs,mathtools,booktabs,array,geometry,enumitem,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathcal N}
\newcommand{\Ssq}{\mathcal S}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Norm}{\operatorname{N}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\GF}{\operatorname{GL}}
\newcommand{\PG}{\operatorname{PG}}
\newcommand{\PP}{\mathbb P}

\newcommand{\A}{\mathbb A}
\newcommand{\barF}{\overline{\F}_q}
\title{Differential uniformity beyond patched monomials in odd characteristic}
\author{} 
\date{}
\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
We investigate alternative constructions of almost perfect nonlinear (APN) functions proposed in Question 8.7 of Bartoli and St\u{a}nic\u{a} (2026). For character-patched linearized polynomials, we obtain an exact formula for the differential table in terms of a single elementary function and show that APN examples occur only over fields of order $5$ or $7$. For arbitrary Dembowski--Ostrom (DO) branches, we prove that differential uniformity at most two forces both branches to be planar for $q>81$, and that the same implication also holds at $q=49$. We construct APN counterexamples over $\F_{25}$ and $\F_{27}$, leaving only $\F_{81}$ in the determination of the optimal threshold. We also establish rigidity and collision criteria for planar branches. The two-exponent construction admits infinite families through a reparametrization of known generalized Ness--Helleseth functions; we distinguish these from genuinely different finite examples by CCZ invariants. For a quartic-character subfamily with $q\equiv1\pmod4$, a three-solution construction yields a uniform non-APN bound for the quadratic exponent. For Gold exponents $p^k+1$ with $1\le k<n$ and $n/\gcd(n,k)$ odd, we prove a further exclusion criterion; for the specified four-term family it is enough that $p^{n-4\min(k,n-k)}\ge21233664$. Relative norms and low-order Frobenius relations yield additional sufficient conditions. The finite claims used in the main arguments are accompanied by deterministic verification procedures. The remaining cases are explicitly identified.
\end{abstract}

\section{Introduction}\label{sec:intro}
Differential uniformity is a standard measure of resistance to differential cryptanalysis and was formalized for cryptographic mappings by Nyberg \cite{Nyberg}. For $F:\F_q\to\F_q$, put
\[
\Delta_F(a,b)=\#\{x\in\F_q:F(x+a)-F(x)=b\},\qquad
\delta_F=\max_{a\ne0,b}\Delta_F(a,b).
\]
In characteristic two the minimum possible differential uniformity is two; functions attaining it are called almost perfect nonlinear (APN). In odd characteristic the minimum is one, attained by perfectly nonlinear (PN), or planar, functions. Thus APN and PN are distinct here: their differential uniformities are two and one, respectively.

Planar functions arose in the study of finite projective planes by Dembowski and Ostrom \cite{DO}. In odd characteristic, the homogeneous quadratic part of a quadratic planar map is represented by a Dembowski--Ostrom (DO) polynomial. Planar DO polynomials also encode commutative presemifields of odd order \cite{CH}, linking the present differential problem with finite geometry and algebra.

Character-dependent patching is one way to build nonlinear maps from simple algebraic pieces. It is also relevant to arithmetization-\allowbreak oriented cryptography, where arithmetic over prime fields is used in multiparty computation and zero-knowledge protocols. Budaghyan and Pal \cite{BP} studied APN permutations related to known power-function classes and presented quadratic-character-defined binomial permutations with differential uniformity at most five. Their small-field computations suggested an infinite APN subfamily. A typical patched monomial has the form $(\eta(x)+u)x^d$, with $\eta$ the quadratic character.

The immediate source of this paper is Question~8.7 of Bartoli and St\u{a}nic\u{a} \cite{BS}. They proved that the principal family $x^{(q+3)/2}+ux^2$ is not APN for $q\ge2719$ and $u\notin\{0,\pm1\}$, reported finite verification for $125<q<2719$, and extended their nonexistence analysis to cubic and Gold-type exponents by function-field estimates, character sums and computation. Their question asks whether the obstruction for a single patched monomial can be avoided by using (i) patched linearized polynomials, (ii) sums of two patched monomials, or (iii) DO polynomials with character-dependent coefficients. These three alternatives organize our study.

The two-monomial case also has a relevant antecedent: Ness and Helleseth introduced a ternary APN binomial family \cite{Ness}, and subsequent work developed its odd-characteristic generalizations and differential spectra \cite{Zeng,Xia}. Accordingly, the infinite family exhibited here is identified as a reparametrization of a known generalized Ness--Helleseth family, not as a new APN family. For finite examples, exponent orbits and graph-difference statistics are used to distinguish certain constructions from the single-patch CCZ classes.

A further direction, distinct from the three alternatives in Question~8.7, is suggested by the same character-patching principle. When $q\equiv1\pmod4$, the map $x\mapsto x^{(q-1)/4}$ partitions $\F_q^*$ into four quartic classes; its square is the quadratic-character map $x\mapsto x^{(q-1)/2}$. Thus the two-class quadratic-character patching paradigm studied by Budaghyan and Pal \cite{BP} naturally leads to a four-branch version in which the four quartic classes receive separate coefficients. We study this order-four extension through the family defined in \eqref{eq:family}. This provides the research motivation for the quartic-character part of the paper without identifying it with an alternative explicitly listed in Question~8.7.

The results obtained in this paper are as follows. For linearized patches $(\eta(x)+u)L(x)$, we derive an exact fibre formula for the difference distribution and show that APN cases occur only for $q=5$ or $q=7$. For sums of two patched monomials, we give the above reparametrized infinite-family instance and verify finite examples outside the CCZ classes of single-patch functions.

For a patch formed from two arbitrary DO branches, kernel directions of the polar bilinear maps yield an obstruction independent of the number and exponents of the DO terms: if $q>81$, or if $q=49$, and the differential uniformity is at most two, both branches must be planar. We give APN counterexamples over $\F_{25}$ and $\F_{27}$, so the unresolved sharp eventual threshold is between $27$ and $81$ and the only intervening prime-power case not settled by the implication is $q=81$. We also obtain collision identities and rigidity criteria for planar branches, and show that distinct planar branches can produce a PN patch.

For the quartic-character family with $q\equiv1\pmod4$, a three-solution construction gives a non-APN threshold for the quadratic exponent. For a Gold exponent $p^k+1$, we assume throughout that $1\le k<n$ and $n/\gcd(n,k)$ is odd. Under this admissibility condition, inverse-Frobenius and polar-elimination arguments give an exclusion criterion for a general four-branch patch with two nonzero coefficients not equal up to sign; for the particular family \eqref{eq:family}, the explicit sufficient condition is $p^{n-4\min(k,n-k)}\ge21233664$. Relative-norm criteria and cyclic Kummer covers associated with low-order Frobenius relations give further sufficient conditions in complementary parameter ranges. The latter estimates use cohomological point-counting, and are kept distinct from the elementary finite-field arguments. Finite claims are accompanied by deterministic verification procedures; necessary-condition searches are not presented as completed classifications, and the general order-$81$ problem remains open.

The paper is organized as follows. Section~2 gives the notation and counting tools. Section~3 treats the linearized and two-monomial constructions, the DO-branch obstruction, and collisions between planar branches. Section~4 studies the quartic-character family through its quadratic- and Gold-exponent cases and relative-norm criteria. Section~5 develops the low-order Frobenius and Kummer arguments. Section~6 records the finite verifications and the unresolved order-$81$ problem, and Section~7 concludes with open questions.

\section{Notation and counting tools}\label{sec:prelim}
Throughout, $p$ is an odd prime, $q=p^n$, and $\F_q$ is the field with $q$ elements. The quadratic character $\eta$ is extended by $\eta(0)=0$. Write $\Ssq=\{x\in\F_q^*: \eta(x)=1\}$ and $\N=\{x\in\F_q^*: \eta(x)=-1\}$. For a map $F:\F_q\to\F_q$, put
\[
D_aF(x)=F(x+a)-F(x),\qquad
\Delta_F(a,b)=\#\{x:D_aF(x)=b\},\qquad
\delta_F=\max_{a\ne0,b}\Delta_F(a,b).
\]
The global differential spectrum is denoted by $\Omega_j(F)=\#\{(a,b):a\ne0,\ \Delta_F(a,b)=j\}$. We call $F$ PN if $\delta_F=1$ and APN if $\delta_F=2$. Statements concerning $\delta_F\le2$ include both cases.

A linearized polynomial is an $\F_p$-linear map $L(x)=\sum_{i=0}^{n-1}\ell_i x^{p^i}$. A DO polynomial is a homogeneous quadratic map over $\F_p$, represented by $Q(x)=\sum_{0\le i\le j<n}q_{ij}x^{p^i+p^j}$. Its polar map
\begin{equation}\label{eq:polar}
B_Q(x,y)=Q(x+y)-Q(x)-Q(y)
\end{equation}
is symmetric and $\F_p$-bilinear. In particular $Q(cx)=c^2Q(x)$ for $c\in\F_p$ and $B_Q(x,x)=2Q(x)$. Conversely every homogeneous quadratic map in $\F_p$-coordinates has a DO representation: each coordinate function is an $\F_p$-linearized trace functional, and its products expand into terms of the indicated form. The function $Q$ is PN precisely when $B_Q(a,\cdot)$ is invertible for every $a\ne0$.

If $q\equiv1\pmod4$, fix a generator $\gamma$ of $\F_q^*$, put $\iota=\gamma^{(q-1)/4}$, and write
\[
\vartheta(x)=x^{(q-1)/4},\quad C_j=\{x\ne0:\vartheta(x)=\iota^j\}\quad(0\le j<4).
\]
Thus $\iota^2=-1$ and $\eta(x)=\vartheta(x)^2$. For estimates we identify the fourth roots of unity with complex fourth roots by a fixed isomorphism. In algebraic identities $\vartheta$ takes values in $\F_q$.

\begin{lemma}[Character counting]\label{lem:char}
Let $f_1,\ldots,f_t\in\F_q(X)^*$ and let $\chi$ be a multiplicative character of order $d$. Let $\mathcal D$ be a finite set of geometric points of $\PP^1$ containing the zeros and poles of all the $f_i$, and exclude $\mathcal D$ from the parameter domain. If the classes of $f_i$ are independent modulo $d$-th powers over $\barF(X)$, then every specified $d$-th root of unity character pattern occurs provided the character expansion has positive lower bound. More precisely, if $s_{\mathbf e}$ is the number of geometric points at which $\prod_i f_i^{e_i}$ has valuation nonzero modulo $d$, then the nontrivial term with $\mathbf e\ne0$ has absolute value at most
\[
(s_{\mathbf e}-2)\sqrt q+|\mathcal D|-s_{\mathbf e}
\]
when summing over $\PP^1(\F_q)\setminus\mathcal D$. For an affine sum one may use $(s_{\mathbf e}-1)\sqrt q+|\mathcal D|$.
\end{lemma}
\begin{proof}
Expand the product of the $t$ indicator functions by the orthogonality of the character group. A nonzero index gives a nonconstant Kummer local system; the usual multiplicative character-sum bound (or the rank-one tame Euler characteristic formula and the Riemann hypothesis for curves) gives the first estimate on the maximal unramified open subset of $\PP^1$. Removing additional rational points costs at most one per point. The affine bound follows by omitting infinity and weakening the constant. See \cite{LN,Stichtenoth}. An exclusive valuation relatively prime to $d$ for each numerator is sufficient for independence.
\end{proof}

\begin{table}[htbp]\centering\small
\caption{Principal symbols used in the paper.}\label{tab:notation}
\begin{tabular}{@{}p{.25\linewidth}p{.68\linewidth}@{}}\toprule
Symbol & Meaning\\\midrule
$q,p,n$ & Field order, characteristic and extension degree\\
$\eta,\vartheta,C_j$ & Quadratic character, quartic character, quartic classes\\
$Q_+,Q_-,B_Q$ & DO branches and polar map\\
$\Delta_F,\delta_F,\Omega_j$ & Differential count, uniformity and global spectrum\\
$A_j,U,V,D,\beta$ & Quartic coefficients; selected coefficients; $D=U-V$, $\beta=U/D$\\
$g,r,K,s,\sigma$ & $g=\gcd(n,k)$, $r=n/g$, $K=\F_{p^g}$, $s=p^g$, $\sigma(x)=x^{p^k}$\\
$k_*,m$ & $k_*=\min(k,n-k)$; $m=p^{k_*}$ after exponent normalization\\
$\ell,h,P$ & Local cyclic Frobenius parameters, $P=p^h$ (Section~\ref{sec:cyclic})\\
$C_Q,K_Q,L_Q$ & Tensor map, its kernel, and annihilator (Section~\ref{sec:finite})\\\bottomrule
\end{tabular}\end{table}

\section{Character patches and quadratic branches}\label{sec:patches}
\subsection{Patched linearized polynomials}\label{sec:linear}
Let $G(x)=\eta(x)x$ and $F(x)=(\eta(x)+u)L(x)$, with $L$ linearized and $u\in\F_q$ arbitrary. The sign $\eta(x)$ is in the prime field; hence
\begin{equation}\label{eq:linear}
D_aF(x)=L(D_aG(x))+uL(a).
\end{equation}

\begin{theorem}\label{thm:linear}
For any $a\ne0$ and $b\in\F_q$,
\[
\Delta_F(a,b)=\sum_{\substack{t\in\F_q\\ L(t)=b-uL(a)}}\Delta_G(a,t).
\]
In particular,
\begin{equation}\label{eq:linearbound}
\delta_F\ge\delta_G=\begin{cases}(q+3)/4,&q\equiv1\pmod4,\\(q+1)/4,&q\equiv3\pmod4.\end{cases}
\end{equation}
Equality holds whenever $L$ is a permutation. The function $F$ is APN if and only if $q\in\{5,7\}$ and $L$ is nonzero as a function.
\end{theorem}
\begin{proof}
The table identity follows immediately from \eqref{eq:linear}. Fix $a\ne0$, and for $s,t\in\{1,-1\}$ let
\[
C_{s,t}(a)=\{x\ne0,-a:\eta(x+a)=s,\ \eta(x)=t\}.
\]
To derive the count, write
\[
4\mathbf 1_{C_{s,t}(a)}(x)=(1+s\eta(x+a))(1+t\eta(x))
\]
for $x\ne0,-a$, and sum over $x$. The two linear character sums are $\eta(-a)$ and $\eta(a)$ after translating the variable, while
$\sum_x\eta(x(x+a))=-1$; deleting $x=0,-a$ gives
\begin{equation}\label{eq:signcounts}
4|C_{s,t}(a)|=q-2-s\eta(a)-t\eta(-a)-st.
\end{equation}
For $x\in C_{s,t}(a)$, the derivative is
\[
D_aG(x)=s(x+a)-tx.
\]
If $s=t$, this is the constant $sa$. If $t=-s$, it is $s(2x+a)$, which is injective on that sign branch because $2s\ne0$. Thus, for a fixed output outside $\{a,-a\}$, at most one point from each of the two opposite-sign branches contributes. Neither opposite-sign branch contributes to $a$ or $-a$: the equation $s(2x+a)=\pm a$ would force $x=0$ or $x=-a$, both excluded. The two boundary points have derivative values $\eta(a)a$ and $\eta(-a)a$.

If $\eta(-1)=1$, the two boundary values agree, and the larger constant fibre is obtained from the branch $s=\eta(a)$; its size is
$(q-5)/4+2=(q+3)/4$. If $\eta(-1)=-1$, the boundary values are opposite, and each constant fibre has size $(q-3)/4+1=(q+1)/4$. Every other fibre has size at most two. For $q=3$, direct substitution gives that $G$ is PN. For $q\ge5$ the displayed largest fibres give the asserted value of $\delta_G$ (the remaining fibres have size at most two, which is no larger than the displayed value). Since every nonzero $\F_p$-linear map on $\F_3$ is a permutation, the $q=3$ case is PN for every nonzero $L$; adding $uL(x)$ only translates each derivative output. The same translation observation applies for every $q$. In the prime fields of orders $3,5,7$, every nonzero linearized map is a permutation. For $q=5,7$ the displayed value is two, whereas for $q>7$ it is at least three. The zero map makes $F$ constant. This proves the classification.
\end{proof}

\subsection{Two patched monomials and CCZ separation}\label{sec:multi}
\subsubsection{A literal infinite family and its limitations}
Consider
\begin{equation}\label{eq:twopatch}
F(x)=(\eta(x)+u_1)x^{d_1}+(\eta(x)+u_2)x^{d_2},\qquad d_1,d_2>0.
\end{equation}
Put $H=(q-1)/2$. If $d_2\equiv d_1+H\pmod{q-1}$ and $u_1\ne-1$, then
\begin{equation}\label{eq:complement}
F(x)=(1+u_1)(1+v\eta(x))x^{d_1},\qquad v=\frac{1+u_2}{1+u_1}.
\end{equation}
This follows by multiplying out the two terms for $x\ne0$, and both sides vanish at zero.

\begin{proposition}\label{prop:infinite}
For $q=7^n$ with $n>1$ odd, the choice $d_1=q-2$, $d_2=(q-3)/2$, $u_1=3$, $u_2=4$ gives an APN function of the form \eqref{eq:twopatch}. Both parameters are outside $\{0,1,-1\}$.
\end{proposition}
\begin{proof}
By \eqref{eq:complement} the function equals $4(x^{q-2}+3x^{(q-3)/2})$. The generalized Ness--Helleseth criterion \cite{Ness,Zeng,Xia} states, in particular, that $x^{q-2}+v x^{(q-3)/2}$ is APN for $q\equiv3\pmod4$, $q>7$, if $\eta(v+1)=\eta(v-1)=-\eta(5v-3)$. In $\F_7$, $4,2$ are squares and $12=5$ is a nonsquare; these characters remain unchanged in odd-degree extensions. Nonzero output scaling preserves the differential uniformity.
\end{proof}
This answers the literal existence question affirmatively, but does not give a new APN equivalence class. More generally, composing a single patch $(\eta(x)+u)x^d$ with an output linearized map yields a sum supported on the orbit
\begin{equation}\label{eq:orbit}
\mathcal O(d)=\{p^j d+\epsilon H\pmod{q-1}:0\le j<n,\ \epsilon=0,1\}.
\end{equation}
Thus distinct orbits obstruct representation by an output linearized composition of a single patched monomial, though not by arbitrary EA or CCZ equivalence.

\subsubsection{Graph-difference invariants}
Two maps are CCZ-equivalent if their graphs in the additive group $\F_q^2$ are related by an affine permutation over $\F_p$. The quantities $\Delta_F(a,b)$ are the intersection sizes of the graph with its translates. For an APN function,
\begin{equation}\label{eq:omegarel}
\Omega_0=\Omega_2,\qquad \Omega_1=q(q-1)-2\Omega_2.
\end{equation}
If $F=(\eta+u)x^d$, then $F(cx)=c^dF(x)$ for every square $c\ne0$. Consequently
\begin{equation}\label{eq:divisibility}
(q-1)/2\mid\Omega_j(F).
\end{equation}
For ordinary power maps the stronger divisor $q-1$ applies. For the two-patch function \eqref{eq:twopatch} the corresponding divisor is $\gcd(d_2-d_1,(q-1)/2)$.

\begin{proposition}\label{prop:ccz}
If $F$ is APN and $(q-1)/2\nmid\Omega_2(F)$, it is not CCZ-equivalent to any single patched monomial or power map over $\F_q$. A finer CCZ invariant is
\[
H_j(F)=\#\{\Lambda\in\PP_{\F_p}(\F_q^2):\ |\Lambda\cap\mathscr D_2(F)|=j\},\qquad
\mathscr D_2(F)=\{(a,b):a\ne0,\Delta_F(a,b)=2\},
\]
where $\Lambda$ denotes a one-dimensional vector subspace, including zero. Here $0\le j\le p-1$ and $\sum_j jH_j=\Omega_2$.
\end{proposition}
\begin{proof}
An affine graph equivalence sends differences by its linear part, preserving every translate-intersection cardinality. In particular it sends $\mathscr D_2(F)$ onto the corresponding set of the equivalent function and permutes the prime-field lines. This proves both assertions, using \eqref{eq:divisibility}.
\end{proof}
For example, over $\F_{11}$ the function $x^8+x^7+7x^3+8x^2$ has global differential spectrum $(34,42,34)$, so $5\nmid34$. Its exponents arise from $d_1=2,d_2=3,u_1=8,u_2=7$ and are in distinct orbits \eqref{eq:orbit}. This is a finite example genuinely outside the CCZ classes of single patches. The finite verification in Section~\ref{sec:finite} provides additional examples. These separation statements refer to the specified comparison families, not all known APN maps.

\subsection{Planarity of DO branches: a uniform obstruction}\label{sec:do}
Consider a general quadratic patch
\begin{equation}\label{eq:DO}
F(0)=0,\qquad F(x)=Q_s(x)\quad\text{when }\eta(x)=s,\ s\in\{1,-1\}.
\end{equation}
No restrictions on the number or coefficients of the DO terms are imposed.

\subsubsection{The prime-field line obstruction}
Let $\Ssq_s^0=\{0\}\cup\{x:\eta(x)=s\}$ and $C_s^0(a)=\Ssq_s^0\cap(\Ssq_s^0-a)$. Including zero is valid because both quadratic branches vanish there. By \eqref{eq:signcounts},
\begin{equation}\label{eq:csize}
|C_s^0(a)|=\begin{cases}(q+3)/4,&\eta(-1)=1,\ \eta(a)=s,\\
(q-1)/4,&\eta(-1)=1,\ \eta(a)=-s,\\(q+1)/4,&\eta(-1)=-1.\end{cases}
\end{equation}
For $x\in C_s^0(a)$,
\begin{equation}\label{eq:samebranch}
D_aF(x)=Q_s(a)+B_{Q_s}(a,x).
\end{equation}
\begin{lemma}\label{lem:kernel}
If $B_{Q_s}(a,v)=0$ with $av\ne0$, then
\[
\delta_F\ge \max_{z\in\F_q}\#((z+\F_pv)\cap C_s^0(a)).
\]
If $\delta_F\le2$, necessarily $(p-8)q\le p$. More generally $\rank B_{Q_s}(a,\cdot)\ge\lceil\log_p(|C_s^0(a)|/2)\rceil$.
\end{lemma}
\begin{proof}
For $x\in C_s^0(a)$ and $t\in\F_p$, bilinearity gives
$B_{Q_s}(a,x+tv)=B_{Q_s}(a,x)+tB_{Q_s}(a,v)=B_{Q_s}(a,x)$.
Thus every coset of $\F_pv$ contributes a single derivative value, and its intersection with $C_s^0(a)$ has size at most two when $\delta_F\le2$. There are exactly $q/p$ such cosets. Since \eqref{eq:csize} gives $|C_s^0(a)|\ge(q-1)/4$, we obtain
$(q-1)/4\le2q/p$, equivalently $(p-8)q\le p$. More generally, the image of the linear map $B_{Q_s}(a,\cdot)$ has size $p^r$, where $r=\rank B_{Q_s}(a,\cdot)$. Formula \eqref{eq:samebranch} and $\delta_F\le2$ imply
$|C_s^0(a)|\le2p^r$, which gives the asserted rank bound.
\end{proof}
Thus for $p\ge11$ a patch with $\delta_F\le2$ has two PN branches, without any restriction on $n$.

\subsubsection{A six-point character criterion}
If $B_{Q_s}(a,v)=0$, then any three points $x-v,x,x+v$ in $C_s^0(a)$ give three solutions of the same derivative equation. In order to force such a triple, it is enough to find $x$ for which all six (not necessarily distinct) translates
\[
x-v,\quad x,\quad x+v,\quad x+a-v,\quad x+a,\quad x+a+v
\]
belong to $\{0\}\cup\{z:\eta(z)=s\}$. Let $\mathcal C$ be the set of distinct shifts in
\[
\{-v,0,v,a-v,a,a+v\},\qquad d_0=|\mathcal C|\le6,
\]
and let $N_s$ be the number of $x$ for which $\eta(x+c)\in\{0,s\}$ for every $c\in\mathcal C$ and for which no translate is zero. (The zero cases are allowed in $C_s^0(a)$, but excluding them here only makes the lower bound stronger.) For a nonempty subset $I\subseteq\mathcal C$, put
\[
S_I=\sum_{x\in\F_q}\eta\!\left(\prod_{c\in I}(x+c)\right).
\]
If $j=|I|$ is odd, the associated square-free polynomial has degree $j$ and the standard hyperelliptic point-count estimate gives
$|S_I|\le(j-1)\sqrt q$. If $j$ is even, the two points at infinity give
$|S_I+1|\le(j-2)\sqrt q$. For $j=1$ the sum is zero, and for $j=2$ it is exactly $-1$. These are the only character-sum estimates used in this subsection.

For clarity, introduce
\[
P_s(x)=\prod_{c\in\mathcal C}(1+s\eta(x+c)).
\]
At a point outside the $d_0$ boundary values $x=-c$, this product is $2^{d_0}$ precisely when all $d_0$ signs equal $s$, and is zero otherwise. At a boundary point its absolute value is at most $2^{d_0-1}$. Consequently
\begin{equation}\label{eq:indicatorboundary}
2^{d_0}N_s\ge \sum_xP_s(x)-d_0 2^{d_0-1}.
\end{equation}
Expanding the product gives
\[
\sum_xP_s(x)=q+\sum_{\varnothing\ne I\subseteq\mathcal C}s^{|I|}S_I.
\]
For $d_0=6$, the sum of the square-root coefficients is
\[
\binom63\!\cdot2+\binom65\!\cdot4
+\binom64\!\cdot2+\binom66\!\cdot4
=40+24+30+4=98.
\]
The even-cardinality terms contribute the constant correction
$\binom62+\binom64+\binom66=15+15+1=31$, and the boundary correction in \eqref{eq:indicatorboundary} is at most $6\cdot2^5=192$. For $d_0<6$, each of these three budgets is no larger. Hence
\begin{equation}\label{eq:sixgeneral}
2^{d_0}N_s\ge q-98\sqrt q-223.
\end{equation}

Suppose now that $q\equiv3\pmod4$. The involution $x\mapsto-a-x$ sends the shift $c$ to $a-c$, which permutes $\mathcal C$, and
\[
\eta((-a-x)+(a-c))=\eta(-(x+c))=-\eta(x+c).
\]
The reflection permutes the subsets $I\subseteq\mathcal C$ of each fixed cardinality and changes the corresponding summand by the factor $(-1)^{|I|}$. Hence the total contribution of all subsets of any odd cardinality is zero: non-fixed subsets cancel in pairs, and a fixed odd subset has sum zero by the same sign change. The square-root budget is therefore just
$\binom64\cdot2+4=34$, while the even-cardinality constant correction remains at most $31$. The boundary points $-c$ are paired by the same involution. In each non-fixed pair at most one of the two values of $P_s$ is nonzero, and that value is at most $2^{d_0-1}$. There are at most three such pairs when $d_0=6$, giving a total at most $3\cdot2^5=96$. If a boundary point is fixed, then $c=a/2$; for $d_0>1$ the remaining shifts occur in opposite pairs and the corresponding two factors multiply to zero, so the fixed point contributes zero. The cases $d_0<6$ only decrease the bound. We obtain
\begin{equation}\label{eq:sixminus}
2^{d_0}N_s\ge q-34\sqrt q-127\qquad(q\equiv3\pmod4).
\end{equation}
The right side of \eqref{eq:sixgeneral} is positive for $q\ge10049$, since
$10049-98\sqrt{10049}-223>0$ and the function $X^2-98X-223$ is increasing for $X\ge49$. Similarly, the right side of \eqref{eq:sixminus} is positive for $q\ge1399$, since
$1399-34\sqrt{1399}-127>0$ and $X^2-34X-127$ is increasing for $X\ge17$. Thus for every nonzero kernel pair $(a,v)$ and each sign $s$, a suitable $x$ exists. The three points $x-v,x,x+v$ then lie in the same branch and give a triple collision. This contradicts $\delta_F\le2$.

\begin{proposition}\label{prop:analyticDO}
Both branches of \eqref{eq:DO} are PN whenever $\delta_F\le2$ and one of the following holds:
\begin{enumerate}[label=(\roman*)]
\item $p\ge11$, with no restriction on $n$;
\item $p\in\{3,5,7\}$, $q\equiv1\pmod4$ and $q\ge10049$;
\item $p\in\{3,5,7\}$, $q\equiv3\pmod4$ and $q\ge1399$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $p\ge11$, Lemma~\ref{lem:kernel} already excludes a nonzero kernel direction in every characteristic and every extension degree. For $p\in\{3,5,7\}$, the positivity just proved excludes every nonzero kernel direction by the six-point argument. Thus $B_{Q_s}(a,\cdot)$ is injective, hence bijective, for every $a\ne0$ and both signs $s$. This is exactly the PN property of both DO branches.
\end{proof}

\subsubsection{Finite reduction and counterexamples}
Normalize a possible kernel pair by $t=a/v$, $\epsilon=s\eta(v)$, and define
\[
E_\epsilon(t)=\{z:\eta(z),\eta(z+t)\in\{0,\epsilon\}\},\qquad
M_\epsilon(t)=\max_z\#((z+\F_p)\cap E_\epsilon(t)).
\]
By symmetry and $\F_p$-bilinearity of the polar map, all the pairs $(ct,\epsilon)$ and $(c/t,\epsilon\eta(t))$, $c\in\F_p^*$, are available for the kernel test. Therefore define
\begin{equation}\label{eq:kernelbad}
\mathcal E_q=\{(t,\epsilon):M_\epsilon(ct)\le2,\ M_{\epsilon\eta(t)}(c/t)\le2\text{ for every }c\in\F_p^*\}.
\end{equation}
An empty $\mathcal E_q$ suffices to prove planarity of both branches. Table~\ref{tab:kernel} gives the required exhaustive computations. The field arithmetic and loop structure are described in Section~\ref{sec:finite}; the test is independent of the DO coefficients.
\begin{table}[htbp]\centering\small
\caption{Kernel-direction verification in the remaining fields above order $81$, together with order $49$. The initial count uses $M_\epsilon(t)\le2$; the final count uses \eqref{eq:kernelbad}.}\label{tab:kernel}
\begin{tabular}{rrrrr}\toprule
$p$&$n$&$q$&Initial&Final\\\midrule
3&5&243&60&0\\3&6&729&102&0\\3&7&2187&0&0\\3&8&6561&0&0\\
5&3&125&12&0\\5&4&625&0&0\\5&5&3125&0&0\\
7&2&49&0&0\\7&3&343&0&0\\7&4&2401&0&0\\\bottomrule
\end{tabular}\end{table}
\begin{theorem}[Uniform planarity obstruction]\label{thm:DO}
Let $q$ be an odd prime power. If $q>81$ or $q=49$, then for every DO patch \eqref{eq:DO},
\[
\delta_F\le2\quad\Longrightarrow\quad Q_+,Q_-\text{ are PN}.
\]
There are APN patches with both branches nonplanar over $\F_{25}$ and $\F_{27}$. Consequently the least threshold $q_0$ for the displayed implication at all odd prime powers $q>q_0$ belongs to $\{27,81\}$.
\end{theorem}
\begin{proof}
The large characteristic cases follow from Lemma~\ref{lem:kernel}; the rest follow from Proposition~\ref{prop:analyticDO} and Table~\ref{tab:kernel}. The only prime powers between $27$ and $81$ not covered by $p\ge11$ are $49$ and $81$. It remains to exhibit the claimed lower-bound certificates.

For $\F_{25}=\F_5[\alpha]/(\alpha^2+\alpha+1)$, write $x=r+s\alpha$ and set
\[
Q_+(x)=r^2+\alpha(rs+s^2),\qquad
Q_-(x)=2s^2+\alpha(rs+s^2).
\]
The nonzero kernel pairs $(\alpha,3+\alpha)$ for $Q_+$ and $(1,1)$ for $Q_-$ certify nonplanarity. Direct evaluation of all $24\cdot25$ differential entries gives spectrum $(144,312,144)$.

For $\F_{27}=\F_3[\alpha]/(\alpha^3+2\alpha^2+1)$, use the coordinate monomial vector
\[
(x_0^2,x_0x_1,x_0x_2,x_1^2,x_1x_2,x_2^2)^T.
\]
The branch matrices are
\[
C_+=\begin{pmatrix}2&1&1&2&0&1\\1&1&1&2&1&2\\1&1&0&0&1&0\end{pmatrix},\qquad
C_-=\begin{pmatrix}2&1&1&2&0&1\\1&2&0&0&0&1\\1&1&0&0&1&0\end{pmatrix}.
\]
Both branches have $B_{Q_s}(1+\alpha,2+2\alpha+\alpha^2)=0$. Direct differential evaluation gives $(216,270,216)$. The independent verification of these fixed matrices is included in the companion material. Each spectrum has positive $\Omega_2$ and no higher multiplicities, proving the claimed APN property. The possible values of $q_0$ follow.
\end{proof}

\begin{remark}
In characteristic three, the six-factor product admits an additional exact simplification. With $L(z)=z^3-z$ and $A=h^3-h\ne0$, the product with shifts $\pm h+\F_3$ equals $L(z)^2-A^2$. The six-factor quadratic character sum is
\[
\sum_z\eta(L(z)^2-A^2)=3\sum_{\Tr_{q/3}(w)=0}\eta(w^2-A^2)=-1+2K_q(A^2),
\]
where $K_q(c)=\sum_{r\ne0}\psi(r+c/r)$ for the canonical additive character $\psi$. The last identity follows by additive orthogonality and parametrizing the conic $y^2=w^2-A^2$ via $w=(r+A^2/r)/2$. This is an exact reduction, not a further improvement of the uniform threshold.
\end{remark}

\subsection{Collision criteria for planar branches}\label{sec:collision}
For the rest of this section assume $q\equiv1\pmod4$. Then \eqref{eq:DO} is even. If $F(x)=F(y)$ with $y\ne\pm x$, the derivative in direction $y-x$ has the three distinct zero solutions $x,-y,-(y-x)/2$. We obtain
\begin{equation}\label{eq:evenfiber}
\delta_F\le2\quad\Longrightarrow\quad F(x)=F(y)\iff y=\pm x.
\end{equation}
In particular $Q_+(\Ssq)\cap Q_-(\N)=\varnothing$ is necessary. For a planar DO polynomial, $Q(x)=Q(y)$ implies $B_Q(x+y,x-y)=0$, hence $y=\pm x$, and $Q^{-1}(0)=\{0\}$.

\subsubsection{An exact weighted collision identity}
Put
\[
\mathcal I(Q_+,Q_-)=\#\{(x,y)\in\Ssq\times\N:Q_+(x)=Q_-(y)\},\qquad \mathcal T=4\mathcal I.
\]
For a canonical nontrivial additive character $\psi$, define
\[
W_Q(b)=\sum_x\psi(bQ(x)),\qquad V_Q(b)=\sum_x\eta(x)\psi(bQ(x)).
\]
Orthogonality gives
\begin{equation}\label{eq:fouriercollision}
q\mathcal T=\sum_b(W_{Q_+}(b)-1+V_{Q_+}(b))\overline{(W_{Q_-}(b)-1-V_{Q_-}(b))}.
\end{equation}
For planar $Q$ and $b\ne0$, the polar form of the scalar quadratic form
$x\mapsto\Tr_{q/p}(bQ(x))$ is
$(x,y)\mapsto\Tr_{q/p}(bB_Q(x,y))$. If $x\ne0$, the map $y\mapsto B_Q(x,y)$ is a permutation by planarity, so this trace functional cannot vanish for every $y$. The scalar quadratic form is therefore nondegenerate, and its standard finite-field Gauss sum has absolute value $\sqrt q$; hence $|W_Q(b)|=\sqrt q$.

For the second identity, Parseval gives
\[
\sum_{b\in\F_q}|V_Q(b)|^2
=q\sum_{y\in\F_q}\left|\sum_{Q(x)=y}\eta(x)\right|^2.
\]
A planar homogeneous quadratic map has $Q^{-1}(0)=\{0\}$ and every nonzero value in its image has exactly the two preimages $x,-x$. Since $q\equiv1\pmod4$, $\eta(-1)=1$, so the inner sum is $2\eta(x)$ and has squared absolute value $4$. There are $(q-1)/2$ nonzero image values. Also $V_Q(0)=\sum_x\eta(x)=0$. This proves
$\sum_{b\ne0}|V_Q(b)|^2=2q(q-1)$.

If $n$ is odd, choose $c\in\F_p^*$ with $\eta_q(c)=-1$. The substitution $x\mapsto cx$ gives
$W_Q(c^2b)=W_Q(b)$ and $V_Q(c^2b)=-V_Q(b)$. Since $b\mapsto c^2b$ permutes $\F_q^*$, every mixed sum in the expansion of \eqref{eq:fouriercollision} vanishes. Equivalently, scaling both inputs by $c$ interchanges the two character orientations while preserving the equation $Q_+(x)=Q_-(y)$; hence
\[
\mathcal T=\sum_{\substack{x,y\ne0\\Q_+(x)=Q_-(y)}}(1-\eta(xy)).
\]
Indeed the summand is $2$ exactly when the two input characters are opposite and is zero otherwise, and the two orientations have equal cardinality. These identities are exact but need not yield a positive collision count for arbitrary planar branches.

\subsubsection{Input-linearly equivalent branches}
\begin{theorem}\label{thm:carlitz}
Let $Q$ be a planar DO polynomial and $L$ an invertible $\F_p$-linear map. For $Q_+=Q$ and $Q_-=Q\circ L$, the collision number is
\[
\mathcal I=\frac{q-1-\sum_{y\ne0}\eta(yL(y))}{2}.
\]
If the patch has $\delta_F\le2$, then $L(x)=c x^{p^j}$ with $\eta(c)=1$ and $0\le j<n$.
\end{theorem}
\begin{proof}
Planarity gives $Q(x)=Q(L(y))$ precisely for $x=\pm L(y)$. Since $\eta(-1)=1$ and $L$ is a permutation, the displayed formula follows by expanding the two character indicators. If $\mathcal I=0$, every term $\eta(yL(y))$ is $1$. Linearity therefore gives $\eta(L(x)-L(y))=\eta(x-y)$. Normalize by the square $L(1)$ and apply the character-preserving permutation theorem of Carlitz \cite{Carlitz}; the normalized permutation fixing zero and one is a Frobenius power.
\end{proof}

\subsubsection{Monomial planar branches}
\begin{proposition}\label{prop:moncoll}
Suppose $Q_+(x)=Ax^d$ and $Q_-(x)=Bx^e$ are planar DO monomials with $AB\ne0$. Then
\[
\mathcal I=\begin{cases}q-1,&(B/A)^{(q-1)/4}=-1,\\0,&\text{otherwise}.\end{cases}
\]
In the first case $\delta_F\ge3$.
\end{proposition}
\begin{proof}
Planarity implies $\gcd(d,q-1)=\gcd(e,q-1)=2$; in particular both exponents are $2$ modulo $4$. Their images on $\Ssq$ and $\N$ are $AC_0$ and $BC_2$. These are equal precisely under the specified coefficient condition, otherwise disjoint. Every image value in a common class has two preimages in each branch, giving $4(q-1)/4$ ordered pairs. Apply \eqref{eq:evenfiber}.
\end{proof}

\subsubsection{Distinct planar branches may give a planar patch}
\begin{proposition}\label{prop:ternary}
For every $q=3^{2t}$, $t\ge1$, the function $\eta(x)x^2$ is PN, although its two DO branches $x^2$ and $-x^2$ are distinct. More generally $\eta(x)M(x^2)$ is PN for every output linearized permutation $M$.
\end{proposition}
\begin{proof}
Homogeneity reduces the derivative check to direction $1$. Put $z=2x+1$ and $s=\eta(x+1),t'=\eta(x)$. Away from the two boundary points, the derivative equals $sz$ if $s=t'$ and $s(z^2+1)/2$ if $s=-t'$. In the first case $\eta(b^2-1)=1$; reflection $z\mapsto-z$ preserves the common sign, so at most one same-sign solution exists. In the second case characteristic three gives $b^2-1=z^2(z^2-1)$ and hence $\eta(b^2-1)=-1$. Each fixed mixed-sign branch gives at most one solution, since reflection exchanges its endpoint signs. If two opposite mixed branches give the same output, their parameters satisfy $z^2+w^2=-2=1$, contradicting $\eta(z^2-1)=-1$ because $-1$ is a square and $w\ne0$. The boundary values are $1,-1$, disjoint from all other derivative values. Thus the derivative is injective. The last claim follows from $\eta(x)M(x^2)=M(\eta(x)x^2)$.
\end{proof}
This example is a Frobenius output transform of a Coulter--Matthews planar monomial, since $(q+3)/2=3(3^{2t-1}+1)/2$; it is not asserted to be a new planar equivalence class. The proposition shows why a general impossibility theorem must specify whether PN or exact APN functions are under consideration.

\section{Quartic-character patches}\label{sec:quartic-family}
\subsection{Quadratic-exponent patch}\label{sec:quartic}
Throughout Subsection~\ref{sec:quartic} and Section~\ref{sec:cyclic}, assume $q\equiv1\pmod4$. The main family considered here is
\begin{equation}\label{eq:family}
\mathcal F_{d,u_1,u_2}(x)=x^d\left(u_1+u_2x^{(q-1)/4}+x^{(q-1)/2}+x^{3(q-1)/4}\right),
\qquad u_1,u_2\notin\{0,1,-1\},
\end{equation}
which is a quartic-character patch of a power map. We consider its general four-branch form with $F(0)=0$ and
\begin{equation}\label{eq:quarticpatch}
F(x)=A_j x^d\quad(x\in C_j),\qquad A_0,A_1,A_2,A_3\in\F_q.
\end{equation}
The family \eqref{eq:family} is a special case with
\begin{equation}\label{eq:coeff}
\begin{aligned}
A_0&=u_1+u_2+2,& A_2&=u_1-u_2,\\
A_1&=u_1-1+(u_2-1)\iota,& A_3&=u_1-1-(u_2-1)\iota.
\end{aligned}
\end{equation}
Notice that $A_0-A_2=2(u_2+1)$ and $A_0+A_2=2(u_1+1)$ are nonzero for the allowed parameters. In particular $A_0\ne\pm A_2$.

\begin{lemma}\label{lem:quarticbasic}
If $q>29$ and $\delta_F\le2$, all four $A_j$ in \eqref{eq:quarticpatch} are nonzero. If $q\equiv1\pmod8$, $d$ is even and $\gcd(d,q-1)=2$, the four image classes $A_j\gamma^{dj}\langle\gamma^8\rangle$ must be pairwise distinct. Moreover, for every even $d$ and $\delta_F\le2$,
\[
(q-1)/2\mid\Omega_i(F),\qquad 0\le i\le2.
\]
\end{lemma}
\begin{proof}
Here and throughout this section $q\equiv1\pmod4$. If $A_j=0$, the whole class $C_j$, of size $(q-1)/4$, together with $0$, lies in the zero fibre; hence that fibre has size
$t\ge(q+3)/4$. A fibre of size $t$ contributes $t(t-1)$ ordered pairs $(x,y)$ with $x\ne y$ and $F(x)=F(y)$. Each ordered pair determines the nonzero direction $a=y-x$ and a zero derivative value, so $\delta_F\le2$ implies
$t(t-1)\le2(q-1)$. Combining the two inequalities gives
\[
\frac{(q+3)(q-1)}{16}\le2(q-1),
\]
which forces $q\le29$. Thus all four coefficients are nonzero when $q>29$. The restriction $q\equiv1\pmod4$ is essential in this comparison.

If $q\equiv1\pmod8$, then $-1$ is a fourth power and $F$ is even. Since $\gcd(d,q-1)=2$, we have $\gcd(4d,q-1)=8$, so the image of $C_j$ under $x\mapsto A_jx^d$ is exactly the coset $A_j\gamma^{dj}\langle\gamma^8\rangle$. If two such image cosets intersect, there are $x,y$ in distinct quartic classes with $F(x)=F(y)$. Since $-1$ is a fourth power, $y\ne\pm x$, contradicting \eqref{eq:evenfiber}. Hence the four image cosets are pairwise disjoint.

For any quartic patch and every $c\in C_0$, one has $\eta(cx)=\eta(x)$ and $c^d\in C_0$ because $d$ is even. Thus $F(cx)=c^dF(x)$ and
$\Delta_F(ca,c^db)=\Delta_F(a,b)$. The four direction classes therefore have identical row frequencies, and every $\Omega_i$ is initially divisible by $(q-1)/4$.

To obtain the extra factor two for $\Omega_2$, first suppose $q\equiv5\pmod8$. Then $\vartheta(-1)=-1$, so multiplication by $-1$ interchanges direction classes $C_j$ and $C_{j+2}$. Since $F$ is even,
$\Delta_F(-a,b)=\Delta_F(a,b)$ (substitute $x\mapsto-x-a$), and the two corresponding row frequencies agree. Their sum is even, so $\Omega_2$ is divisible by $(q-1)/2$.

If $q\equiv1\pmod8$, then $-1\in C_0$, and evenness gives
$\Delta_F(a,b)=\Delta_F(a,-b)$. Moreover $\Delta_F(a,0)=1$: the equation $F(x+a)=F(x)$ and evenness imply $x+a=-x$, hence $x=-a/2$, as the alternative $x+a=x$ is impossible. Thus the nonzero outputs with multiplicity two occur in pairs $b,-b$ in each row. Again each row frequency for $\Omega_2$ is even. In either case $\Omega_2$ is divisible by $(q-1)/2$. If $\delta_F\le2$, then for each direction the identities
$\sum_b\Delta_F(a,b)=q$ and $\#\{b:\Delta_F(a,b)>0\}=q-\#\{b:\Delta_F(a,b)=0\}$ imply $\Omega_0=\Omega_2$ when $\delta_F=2$; when $\delta_F=1$, $\Omega_2=0$ and $\Omega_0=q(q-1)$. In both cases $\Omega_0$ and then $\Omega_1=q(q-1)-\Omega_0-\Omega_2$ have the same divisibility.
\end{proof}
The final assertion explains why the projective invariant in Proposition~\ref{prop:ccz}, rather than mere spectrum divisibility, is needed to distinguish certain quartic examples.

\begin{theorem}[Quadratic quartic patches]\label{thm:quartic}
Let $d=2$ in \eqref{eq:quarticpatch}. Suppose that for some $i\ne j$ the coefficients $U=A_i,V=A_j$ satisfy $UV\ne0$ and $U\ne\pm V$. If
\begin{equation}\label{eq:quarticbound}
q\ge3586^2=12859396,
\end{equation}
then $\delta_F\ge3$. In particular, the entire nondegenerate family \eqref{eq:family} with $d=2$ admits no infinite APN family, without any exceptional coefficient pairs.
\end{theorem}
\begin{proof}
Interchanging $i,j$ if necessary, assume $U\ne2V$. Indeed if both directions fail this condition, $3U=0$ and $U=-V$, a contradiction. Write $D=U-V$. In direction $a\ne0$, use $x=az$ and write the normalized mixed-branch derivative as
\[
b(z)=U(z+1)^2-Vz^2=Dz^2+2Uz+U.
\]
It has the same value at $z'=-z-2U/D$. Choose a third candidate in the branch $C_i\to C_i$ by setting $y=(b(z)-U)/(2U)$. Then $U(2y+1)=b(z)$ and, importantly,
\begin{equation}\label{eq:producty}
y=-\frac D{2U}zz'.
\end{equation}
Let $\kappa=\vartheta(-D/(2U))$ and choose $a$ with $\lambda=\vartheta(a)=\kappa\iota^{2j-i}$. If $\vartheta(z)=\vartheta(z')=\iota^j/\lambda$, equation \eqref{eq:producty} implies $\vartheta(y)=\iota^i/\lambda$ automatically. The five remaining tests are
\begin{align*}
\vartheta(z)=\vartheta(z')&=\iota^j/\lambda,\\
\vartheta(z+1)=\vartheta(z'+1)=\vartheta(y+1)&=\iota^i/\lambda.
\end{align*}
Their defining polynomials have degrees $1,1,1,1,2$. The first four roots are distinct because $U,V$ are nonzero and $U\ne\pm V$. The discriminant of $2U(y+1)=Dz^2+2Uz+2U$ is $4U(2V-U)\ne0$. At any root of the four linear factors, $b(z)$ equals $U$ or $-V$; hence $b(z)+U$ is nonzero. Thus all five polynomials have disjoint simple root supports.

The five quartic indicators expand into $4^5=1024$ character terms. For each of the five defining polynomials, exactly $3\cdot4^4=768$ terms have a nonzero exponent modulo four. The five degrees are $1,1,1,1,2$, so the sum of the degree contributions over all active terms is
$768(1+1+1+1+2)=4608$. The affine multiplicative-character bound for a nontrivial term of total square-free degree $d'$ is at most $(d'-1)\sqrt q$; summing the subtracted $1$ over the $1023$ nontrivial terms gives the coefficient
$4608-1023=3585$. There are at most six geometric boundary parameters among the five polynomials (the quadratic contributes at most two). Since these are quartic-character indicators, each numerator has four terms. At a boundary point one numerator equals $1$ and the other four have absolute value at most $4$, so the total boundary loss is at most $6\cdot4^4=1536$. The additional forbidden equation $z=z'$ has at most one solution and costs at most $4^5=1024$ in the unnormalized expansion. The total loss is therefore at most $1536+1024=2560$. Thus
\[
1024N\ge q-3585\sqrt q-2560.
\]
At $q=3586^2$, the right side equals
$3586^2-3585\cdot3586-2560=1026>0$; it is increasing as a function of $\sqrt q$ for $\sqrt q\ge3586$. This proves positivity under \eqref{eq:quarticbound}. The inputs $az,az',ay$ are distinct: the first two differ by construction and the third belongs to a different quartic class. They give the same derivative value. For \eqref{eq:family} use \eqref{eq:coeff} with $(i,j)=(0,2)$. The parameter restrictions give $A_0A_2\ne0$ and $A_0\ne\pm A_2$ directly; no condition on $A_1,A_3$ is needed for this theorem.
\end{proof}

\subsection{Gold exponent: a uniform quadratic-order bound}\label{sec:gold}
In this section let $d=p^k+1$ with $1\le k<n$, and set
\[
g=\gcd(n,k),\quad r=n/g,\quad K=\F_{p^g},\quad \sigma=\operatorname{Frob}_{p^k}.
\]
Assume $r$ is odd. Then $Q(x)=x^{p^k+1}$ is PN: its polar map at $a\ne0$ becomes a nonzero multiple of $z+z^\sigma$ after $x=az$, and $I+\sigma$ is invertible because $\sigma$ has odd order. Its inverse is
\begin{equation}\label{eq:inverse}
\mathcal R=(I+\sigma)^{-1}=\frac12\sum_{j=0}^{r-1}(-1)^j\sigma^j.
\end{equation}
Replacing the output by its $p^{n-k}$-th power interchanges the exponent indices $k$ and $n-k$ and permutes the coefficients of the quartic patch by Frobenius. For estimates we may assume $k=k_*:=\min(k,n-k)$ and put $m=p^{k_*}$. In the admissible range $m\ge5$: the only smaller odd prime power is $3$, which would require $p=3,k_*=1$ and even $n$ from $q\equiv1\pmod4$, contradicting odd $r$.

Select two different quartic classes with coefficients $U,V\ne0$, $U\ne\pm V$. Put $D=U-V$, $\beta=U/D$, so $\beta\notin\{0,1,1/2\}$. The normalized mixed derivative is
\begin{equation}\label{eq:Ha}
H_a(x)=\beta Q(x+a)-(\beta-1)Q(x)=Q(x)+\beta B_Q(x,a)+\beta Q(a).
\end{equation}
We treat separately $\beta\notin K$ and $\beta\in K$.

\subsubsection{Polar elimination for non-fixed-field ratios}
\begin{lemma}\label{lem:elimination}
Suppose $\beta\notin K$, and put $\beta_0=\beta^{\sigma^{-1}}$, $\Delta=\beta-\beta_0\ne0$. For $w\in\F_q\setminus K$ define
\begin{equation}\label{eq:polarh}
H(w)=\frac{w(1-w^\sigma)}{w^\sigma-w},\qquad
 a=\frac{H(w)^\sigma+H(w)+1}{\Delta},\qquad
 x=-\frac{\beta_0H(w)^\sigma+\beta(H(w)+1)}{\Delta}.
\end{equation}
Then $H_a(x)=H_a(x+1)=H_a(x+w^\sigma)$.
\end{lemma}
\begin{proof}
Set $t=w^\sigma$, $X=x+\beta a$, $Y=x^\sigma+\beta a^\sigma$. By \eqref{eq:Ha}, equality of the three outputs is equivalent to
\[
X+Y=-1,\qquad t^\sigma X+tY=-t^{\sigma+1}.
\]
Since $t^\sigma\ne t$, the solution is $X=t(1-t^\sigma)/(t^\sigma-t)$, $Y=-1-X$. Thus $X=H(w)^\sigma$ and $Y^{\sigma^{-1}}=-1-H(w)$. The linear equations $x+\beta a=X$ and $x+\beta_0a=Y^{\sigma^{-1}}$ give \eqref{eq:polarh}.
\end{proof}
Define the six endpoints, as rational functions in $w$, by
\begin{equation}\label{eq:endpoints}
f_0=x,\ f_1=x+1,\ f_2=x+w^m,\qquad g_0=x+a,\ g_1=x+a+1,\ g_2=x+a+w^m.
\end{equation}
For $\zeta=\iota^{i-j}\ne1$, the five tests
\begin{equation}\label{eq:5ratio}
\vartheta(f_1/f_0)=\vartheta(f_2/f_0)=1,\qquad \vartheta(g_j/f_0)=\zeta\quad(j=0,1,2)
\end{equation}
suffice to construct three actual derivative solutions: multiply all inputs and the direction by a common $v\ne0$ with $\vartheta(v)=\iota^j/\vartheta(f_0)$, where here the index $j$ refers to the chosen source class. Then all three inputs lie in that class and all endpoints lie in the chosen target class. The common scaling factor $v$ is nonzero, so the direction $v$ is nonzero. Moreover, $w\notin K$ implies $w^\sigma\notin\{0,1\}$ (otherwise $w\in\{0,1\}\subset K$), so the three normalized inputs $x,x+1,x+w^\sigma$ are pairwise distinct. The common output is multiplied by $Dv^{m+1}$.

\begin{lemma}\label{lem:exclusive}
The five rational functions in \eqref{eq:5ratio} are independent modulo fourth powers in $\barF(w)^*$. Each endpoint in \eqref{eq:endpoints} has $m(m-1)$ simple zeros and the same pole divisor; each has at least $(m-3)(m-1)$ zeros not shared by any of the other endpoints.
\end{lemma}
\begin{proof}
As a rational function over the algebraic closure,
\[
H(w)=-\frac{(w-1)^{m-1}}{(w^{m-1}-1)/(w-1)},\qquad
H'(w)=\frac{w^m(1-w^m)}{(w^m-w)^2}.
\]
It has simple poles at $\F_m\setminus\{0,1\}$ and at infinity, and $H(w)\sim-w$ at infinity. Each of the six endpoints has a pole of order $m$ at each of these $m-1$ places: at finite poles this follows from the nonzero coefficient of $H^m$, and at infinity the leading coefficients are respectively $\beta_0/\Delta$ or $\beta/\Delta$ for the $f$ endpoints and $(\beta_0-1)/\Delta$ or $(\beta-1)/\Delta$ for the $g$ endpoints. None vanishes. The derivative of each endpoint is a nonzero multiple of $H'$, so its zeros are simple outside $w=0,1$. At those two points $H(0)=-1,H(1)=0$; substitution shows all endpoints nonzero. Hence every endpoint has exactly $m(m-1)$ simple zeros.

Endpoints of the same type differ by one of $1,w^m,w^m-1$, so their zero supports are disjoint. If $x+s=x+a+t=0$ for $s,t\in\{0,1,w^m\}$, then $H(w)^m=(\beta-1)s-\beta t$. Taking the unique $m$-th root over the algebraic closure gives $H(w)=c_0+c_1w$ for constants $c_0,c_1$. Because $H$ has finite poles, this identity is not identically satisfied. Clearing the denominator gives at most $m-1$ common zeros for this pair. Each endpoint thus has at most $3(m-1)$ zeros shared with the other type. The remaining simple zeros provide exclusive valuations for each of the five numerators in \eqref{eq:5ratio}. Independence follows.
\end{proof}
\begin{proposition}\label{prop:nonfixed}
If $\beta\notin K$ and
\begin{equation}\label{eq:quadbudget}
q\ge(4608m(m-1)-1021)^2,
\end{equation}
then $\delta_F\ge3$.
\end{proposition}
\begin{proof}
In the $1024$-term character expansion, the exponents on the six endpoints are respectively the negative sum of the five indices and the five indices themselves. Each exponent is nonzero modulo four in $768$ terms. The common pole divisors cancel in the ratios. By Lemmas~\ref{lem:char} and \ref{lem:exclusive}, the total square-root budget is at most $4608m(m-1)-1023$. The union of endpoint roots and roots of $w^m-w$ has size at most $6m(m-1)+m$. Therefore the number of valid affine parameters is bounded below by
\[
1024N\ge q-(4608m(m-1)-1023)\sqrt q-1024(6m(m-1)+m).
\]
To check positivity without suppressing the boundary term, put
$A=4608m(m-1)-1023$ and $B=1024(6m(m-1)+m)$. The lower bound is $q-A\sqrt q-B$. At $\sqrt q=A+2$ it equals $2A+4-B$, and
\[
2A+4-B=1024(3m^2-4m)-2042>0\qquad(m\ge5).
\]
The function $X^2-AX-B$ is increasing for $X\ge A+2$. Thus \eqref{eq:quadbudget}, whose right-hand square root is $A+2$, makes the lower bound strictly positive. The character pattern \eqref{eq:5ratio} then supplies the three solutions.
\end{proof}

\subsubsection{Fixed-field coefficient ratios}
If $\beta\in K$, one can instead choose the two mixed candidates $z=-1/2-\beta t,z+1$ in direction $t\ne0$. They have common normalized value $1/4+\beta(1-\beta)Q(t)$ by polarization. The third candidate $tY$ in the target-to-target branch must satisfy
\begin{equation}\label{eq:addcurve}
Y^m+Y=\frac{1}{4\beta T^{m+1}}-\beta,\qquad T=t.
\end{equation}
The six endpoints of the three candidates are
\begin{equation}\label{eq:fixedends}
-\tfrac12-\beta T,\quad \tfrac12-\beta T,\quad -\tfrac12+(1-\beta)T,\quad \tfrac12+(1-\beta)T,\quad TY,\quad T(Y+1).
\end{equation}
The first two must have equal quartic character and the last four a common character differing from it by $\zeta$. As before, a common scaling supplies the required actual classes.

\begin{lemma}\label{lem:addcover}
The smooth projective model of \eqref{eq:addcurve} is geometrically irreducible and has genus $g_0$ with $2g_0-2=m^2-m-2$. After orienting the coefficient pair so that $\beta\ne2$, the five character ratios of the last five endpoints to the first in \eqref{eq:fixedends} are independent modulo fourth powers in its geometric function field.
\end{lemma}
\begin{proof}
The right side of \eqref{eq:addcurve} has a pole of order $m+1$, prime to $m$, only at $T=0$. At a place over this pole, $m\,v(Y)=-(m+1)e$, where $e$ is the ramification index. Hence $m\mid e$, so the extension has degree $m$ and the polynomial is absolutely irreducible. Over the algebraic closure it is Galois with translations $Y\mapsto Y+c$ for $c^m+c=0$. At the unique point over the pole, $(TY)^{-1}$ is a uniformizer, and each nontrivial translation changes it by an element of valuation $m+2$. The different exponent is therefore $(m-1)(m+2)$. All other points are unramified, and Riemann--Hurwitz gives $2g_0-2=-2m+(m-1)(m+2)$.

The first four endpoints have distinct nonzero roots since $\beta\notin\{0,1,1/2\}$. Over each such root there are $m$ distinct geometric points, at most two of which have $Y=0,-1$. Thus the three required linear numerators have exclusive simple zeros. At $Y=0$, equation \eqref{eq:addcurve} gives $T^{m+1}=1/(4\beta^2)$; at $Y=-1$ it gives $T^{m+1}=1/(4\beta(\beta-2))$. These are nonzero constants if $\beta\ne2$, and each equation has $m+1>4$ simple roots. We may choose one away from all four linear roots. The derivative of the right side with respect to $T$ is nonzero at these points, so $Y$ or $Y+1$ has a simple zero there. Swapping $U,V$ changes $\beta$ to $1-\beta$; both choices cannot equal $2$ unless characteristic three and $\beta=1/2$, already excluded. The exclusive valuations prove independence.
\end{proof}
Adjoin five fourth roots, with constants chosen to impose the desired quartic values. The resulting cover of the base curve has degree $1024$ and is geometrically irreducible. All ramification is tame, of index at most four. The support of the five ratios, together with the excluded $T=0,\infty$, consists of at most $4m+2(m+1)+1+m=7m+3$ geometric points. Consequently its smooth projective genus $g_1$ satisfies
\begin{equation}\label{eq:fixedgenus}
2g_1\le 1024(m^2-m-2)+768(7m+3)+2
=1024m^2+4352m+258.
\end{equation}
There are at most $1024(7m+3)$ excluded points above this support. By Hasse--Weil, the number of rational points on the smooth projective cover is at least
$q+1-(1024m^2+4352m+258)\sqrt q$. Hence a legal rational point exists as soon as
\begin{equation}\label{eq:fixedpositive}
q+1-(1024m^2+4352m+258)\sqrt q>1024(7m+3).
\end{equation}
For $m\ge5$, write $L=4608m(m-1)-1021$, the square-root threshold in \eqref{eq:quadbudget}, and $C_0=1024m^2+4352m+258$. Then
\[
L-C_0=3584m^2-8960m-1279>0.
\]
At $\sqrt q=L$, the left side of \eqref{eq:fixedpositive} minus its right side is
$L(L-C_0)+1-1024(7m+3)>0$ for $m\ge5$; the first term already exceeds the last two terms at $m=5$, and its difference increases with $m$. The expression $X^2-C_0X+1-1024(7m+3)$ is increasing for $X\ge L$ because $L>C_0/2$. Thus \eqref{eq:quadbudget} implies \eqref{eq:fixedpositive}. This proves the same sufficient bound for $\beta\in K$.

\begin{theorem}\label{thm:gold}
Let $d=p^k+1$, $1\le k<n$, $n/\gcd(n,k)$ odd. If the quartic patch \eqref{eq:quarticpatch} has two nonzero coefficients that are not equal up to sign, then $\delta_F\ge3$ whenever \eqref{eq:quadbudget} holds with $m=p^{\min(k,n-k)}$. In particular, for the family \eqref{eq:family}, a simpler sufficient condition is
\begin{equation}\label{eq:goldcompact}
p^{n-4\min(k,n-k)}\ge21233664.
\end{equation}
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:nonfixed} or Lemma~\ref{lem:addcover} and \eqref{eq:fixedgenus} after the output Frobenius normalization. For \eqref{eq:family}, use the coefficient pair $(A_0,A_2)$: the parameter restrictions give $A_0A_2\ne0$ and $A_0\ne\pm A_2$, so no zero-coefficient lemma is needed for this pair. Since $4608^2=21233664$, inequality \eqref{eq:goldcompact} implies \eqref{eq:quadbudget}.
\end{proof}
In particular, the nondegenerate family has no infinite APN family when $p,k$ are fixed and $n$ grows. The result also applies along any admissible sequence with $n-4\min(k,n-k)\to\infty$ for fixed $p$. It does not cover the entire interval of possible Gold indices.

\subsection{Relative-norm criteria}\label{sec:norm}
This section gives an additional criterion for the case of a large fixed field $K$, rather than a small normalized Gold exponent. We use the mixed-mixed-same configuration, now taking the normalized direction $t\in K^*$. The inverse \eqref{eq:inverse} is $K$-linear. Put $s=|K|$ and define
\begin{equation}\label{eq:normparams}
h_0=\mathcal R(2\beta),\quad C=\mathcal R(1/(4\beta)),\quad J_0=\mathcal R(h_0h_0^\sigma/\beta-2\beta).
\end{equation}
Then $h_0+h_0^\sigma=2\beta$, $h_0\ne0,1$, and $C\ne0$. The candidates $z=-1/2-h_0t,z+1$ have common normalized derivative $1/4+(h_0h_0^\sigma+\beta-2\beta^2)t^2$. The third candidate is $C/t+J_0t$. These assertions follow by substituting into \eqref{eq:Ha} and using $t^\sigma=t$. The six endpoints are described by
\begin{equation}\label{eq:normpolys}
\begin{aligned}
f_1&=-1/2-h_0T,& f_2&=1/2-h_0T,\\
f_3&=-1/2+(1-h_0)T,& f_4&=1/2+(1-h_0)T,\\
f_5&=C+J_0T^2,& f_6&=C+(J_0+1)T^2,
\end{aligned}
\end{equation}
where the last two must be divided by $T$. The quartic character on $\F_q$ is the quartic character on $K$ composed with the relative norm. Let $G_i=\Norm_{\F_q/K}(f_i)$ (product of the coefficient conjugates), $G_0=T$, and set
\begin{equation}\label{eq:ratiosnorm}
R_1=G_2/G_1,\quad R_2=G_3/G_1,\quad R_3=G_4/G_1,\quad R_4=G_5/(G_1T^r),\quad R_5=G_6/(G_1T^r).
\end{equation}
Finding $t\in K^*$ with characters $(1,\zeta,\zeta,\zeta,\zeta)$ of these five ratios suffices to produce three solutions.

\subsubsection{Exact degeneracy and relation module}
Let $d_0=[K(\beta):K]$. Since $\mathcal R$ commutes with $\sigma$, $h_0$ has the same orbit length $d_0$. All parameters in \eqref{eq:normparams} belong to $K(\beta)$. In particular the distinct finite root support of $G_0,\ldots,G_6$ has total degree at most $8d_0+1$. Repeated factors caused by a proper parameter subfield occur with odd multiplier $r/d_0$, invertible modulo four.

For $\beta\notin\{0,1,1/2\}$, the following table records the exact possible obstructions to square-free, nonconstant and pairwise coprime norms. In the table $\mathcal O(a)$ is the $\sigma$-orbit of $a$, $a_1=1/(4h_0^2),a_2=1/(4(1-h_0)^2)$, and $b_5=-C/J_0,b_6=-C/(J_0+1)$ when defined.
\begin{table}[htbp]\centering\small
\caption{Norm-polynomial degeneracy tests.}\label{tab:normdeg}
\begin{tabular}{@{}p{.44\linewidth}p{.48\linewidth}@{}}\toprule
Phenomenon&Exact condition\\\midrule
Repeated roots in a linear norm&$d_0<r$\\
Common roots between the two linear pairs&$\beta^{\sigma^j}=\beta-1$ for some $j$\\
Constant quadratic norm&$J_0=0$ or $J_0=-1$\\
Repeated roots of $G_i$, $i=5,6$&$[K(b_i):K]<r$\\
Common roots of $G_5,G_6$&$b_6\in\mathcal O(b_5)$\\
Common roots of $G_i$ and a linear pair&$a_1\in\mathcal O(b_i)$ or $a_2\in\mathcal O(b_i)$\\\bottomrule
\end{tabular}\end{table}
Indeed the linear roots are $\pm1/(2h_0),\pm1/(2(1-h_0))$. No nonzero element of an odd-order Frobenius orbit can be conjugate to its negative. A relation $h_0^{\sigma^j}=1-h_0$ forces $h_0=1/2$, excluded. The other relation $h_0^{\sigma^j}=h_0-1$ is equivalent, by $I+\sigma$, to $\beta^{\sigma^j}=\beta-1$. Such a translation implies $p\mid d_0$, by iteration. The quadratic roots come in pairs with squares $b_i$, so their orbit comparisons give the other rows directly. For full-degree parameters the translation condition can occur only if $p\mid r$, and the number of such parameters is at most $(p-1)s^{r/p}$: the Frobenius power must have order $p$, and each equation $\beta^{\sigma^j}-\beta=-1$ has at most $s^{r/p}$ solutions.

For a more general criterion, let $\mathscr P$ be the set of monic irreducible factors of $T\prod_iG_i$. Form the matrix
\[
M_{P,j}=v_P(R_j)\pmod4,
\quad\mathscr K=\ker M\subseteq(\mathbb Z/4\mathbb Z)^5,
\quad \kappa=|\mathscr K|.
\]
For $\mathbf e\in\mathscr K$, write $\prod_j R_j^{e_j}=c_{\mathbf e}H_{\mathbf e}^4$ with $c_{\mathbf e}\in K^*$. The character pattern $\tau=(1,\zeta,\zeta,\zeta,\zeta)$ is compatible exactly when
\begin{equation}\label{eq:compat}
\vartheta_K(c_{\mathbf e})=\prod_j\tau_j^{e_j}\qquad(\mathbf e\in\mathscr K).
\end{equation}
Necessity is immediate; compatibility means that every geometrically trivial expansion term contributes the same positive main term. It does not by itself imply existence over a small $K$.

\begin{proposition}\label{prop:normbound}
Let $D_0=\sum_{P\in\mathscr P}\deg P\le8d_0+1$. For each row of $M$ let $o_P\in\{1,2,4\}$ be its additive order, and put
\[
\mathscr S=1024\sum_P(1-1/o_P)\deg P.
\]
If \eqref{eq:compat} holds, the number of valid parameters satisfies
\begin{equation}\label{eq:normbound}
1024N\ge\kappa s-(\mathscr S-1024+\kappa)\sqrt s-(1024D_0-\mathscr S).
\end{equation}
\end{proposition}
\begin{proof}
For a nontrivial geometric relation class let $d_{\mathbf e}$ count the finite root support with nonzero valuation modulo four. The Weil bound on the affine line is $(d_{\mathbf e}-1)\sqrt s$ (if infinity is active this is the projective bound; otherwise it is a weakening including removal of infinity). Removing the other forbidden roots costs at most $D_0-d_{\mathbf e}$. Trivial geometric terms contribute at least $s-D_0$ each by compatibility. Summing gives the claimed bound because $\sum_{\mathbf e}d_{\mathbf e}=\mathscr S$: each row has a kernel of size $1024/o_P$. 
\end{proof}

\subsubsection{An explicit relation-matrix test for opposite quartic classes}
Assume throughout this subsection that $\zeta=-1$ and that no conjugate of $\beta$ equals $\beta-1$. Then the four linear root supports of $G_1,G_2,G_3,G_4$ are distinct. Write
\[
L_1=\operatorname{supp}(G_1),\quad L_2=\operatorname{supp}(G_2),\quad
L_3=\operatorname{supp}(G_3),\quad L_4=\operatorname{supp}(G_4),
\]
and put $A=L_1\cup L_2$ and $B=L_3\cup L_4$. Each of $A,B$ is the pair of opposite-root supports associated with one of the two linear pairs. Since every Frobenius orbit has odd length, the two signs give distinct supports. A nonconstant quadratic norm has either a support disjoint from all four $L_i$, or exactly one of $A,B$ as its support. If two quadratic supports meet, they coincide. These assertions are precisely the orbit comparisons in Table~\ref{tab:normdeg}.

For an explicit matrix, let $\epsilon_{5A},\epsilon_{5B}$ record whether the support of $G_5$ is respectively $A$ or $B$, and define $\epsilon_{6A},\epsilon_{6B}$ similarly. An entry is $1$ when the indicated support is shared and $0$ otherwise. Whenever two norms share a support, their underlying Frobenius orbit lengths are equal, so all nonzero entries in that valuation row have the same odd multiplicity. We divide each such row by this common odd factor (and divide the $T$-row by $-r$); this does not change its kernel over $\mathbb Z/4\mathbb Z$. The rows at $T=0$ and at the four linear supports are
\begin{align}
 v_T&=(0,0,0,1,1),\label{eq:normrowT}\\
 v_{L_1}&=(-1,-1,-1,-1+\epsilon_{5A},-1+\epsilon_{6A}),\nonumber\\
 v_{L_2}&=(1,0,0,\epsilon_{5A},\epsilon_{6A}),\nonumber\\
 v_{L_3}&=(0,1,0,\epsilon_{5B},\epsilon_{6B}),\nonumber\\
 v_{L_4}&=(0,0,1,\epsilon_{5B},\epsilon_{6B}).\label{eq:normrowL}
\end{align}
Here the first row is obtained from $(0,0,0,-r,-r)$ by multiplying by the inverse of the odd integer $-r$ modulo four. If $G_i$ has a support of its own, there is in addition the row $e_i$. If $G_5,G_6$ have a common support outside $A\cup B$, the corresponding additional row is $e_4+e_5$; if their common support is $A$ or $B$, its contributions are already included in the corresponding $L_i$ rows. Thus the following list is an explicit computation of $\ker M$.
\begin{center}
\small
\begin{tabular}{@{}p{.39\linewidth}p{.25\linewidth}p{.22\linewidth}@{}}
\toprule
Configuration of the two quadratic supports & Generator(s) of $\mathscr K$ & Constant/target test\\
\midrule
At least one exclusive support & $\mathscr K=0$ & Vacuous\\
Coincident supports (including a common $A$ or $B$) & $(0,0,0,1,-1)$ & $c_{\mathbf e}=1$\\
Exactly one constant norm; the other has support $A$ & $(2,0,0,2,2)$ & $c_{\mathbf e}$ is a fourth power\\
Exactly one constant norm; the other has support $B$ & $(0,2,2,2,2)$ & $c_{\mathbf e}$ is a fourth power\\
$G_5$ has support $A$, $G_6$ has support $B$ & $(1,-1,-1,-1,1)$ & $c_{\mathbf e}=1$\\
$G_5$ has support $B$, $G_6$ has support $A$ & $(1,-1,-1,1,-1)$ & $c_{\mathbf e}=1$\\
\bottomrule
\end{tabular}
\end{center}
All entries are read modulo four. To verify the table, substitute the indicated $\epsilon$-values in \eqref{eq:normrowT}--\eqref{eq:normrowL}; in the constant cases omit the row for the constant norm, and in the coincident-support case use the row $e_4+e_5$. For example, if $G_5$ is constant and $G_6$ has support $A$, the five independent row equations reduce to
\[
e_1+e_5=0,\quad e_2=e_3=0,\quad e_4+e_5=0,\quad
2e_5=0,
\]
so the kernel is generated by $(2,0,0,2,2)$. If $G_5$ has support $A$ and $G_6$ has support $B$, they reduce to
\[
e_1+e_4=0,\quad e_2+e_5=0,\quad e_3+e_5=0,
\quad e_4+e_5=0,
\]
with the $L_1$ row then automatic; this gives the displayed order-four generator. The other rows follow by the same substitutions. The cases are exhaustive because each nonconstant quadratic support is either exclusive or one of $A,B$, the two quadratic supports either coincide or are disjoint, and both quadratic norms cannot be constant simultaneously ($J_0$ cannot equal both $0$ and $-1$).

We now verify the constants in the compatibility condition \eqref{eq:compat}. If the two quadratic supports coincide, then $b_5,b_6$ are conjugate, so $\Norm(b_5)=\Norm(b_6)$ and hence
\[
\Norm\!\left(\frac{J_0}{J_0+1}\right)=1.
\]
It follows directly from $f_5=J_0(T^2-b_5)$ and $f_6=(J_0+1)(T^2-b_6)$ that $G_5/G_6=1$. Thus the relation generator has constant $1$, and its target product is $\zeta\zeta^{-1}=1$.

Suppose exactly one quadratic norm is constant and the other has support $A$ (the case $B$ is identical). The nonconstant quadratic polynomial is proportional to the product of the two linear polynomials belonging to that pair, with proportionality constant $\Norm(-4C)$. If the common support is met at a conjugate root, use the same calculation with $h_0^{\sigma^j}$; relative norms are $\sigma$-invariant, so the proportionality constant is unchanged. Thus we may write the shared squared root as $1/(4h_0^2)$, and then
\[
f_1f_2=h_0^2\left(T^2-\frac1{4h_0^2}\right),
\]
while the quadratic polynomial is $T^2+C$ or $C-T^2$, according as $J_0=0$ or $J_0=-1$; the equality of the squared roots gives the factor $-4C$. The constant quadratic norm is $\Norm(C)$. Consequently the constant in the relation generated by $(2,0,0,2,2)$ (or $(0,2,2,2,2)$) is
\[
 c_{\mathbf e}=\big(\Norm(C)\Norm(-4C)\big)^2
 =\big(\Norm(-4)\Norm(C)^2\big)^2.
\]
Since $q\equiv1\pmod4$, $-4$ is a square in $\F_q$, and its norm is a square in $K$. Thus $c_{\mathbf e}$ is a fourth power in $K$. The target product is also $1$, because every nonzero exponent in the generator is $2$ and $\zeta=-1$.

Finally, if the two quadratic supports are different, one is proportional to the product of the first linear pair and the other to the product of the second, both with the same factor $\Norm(-4C)$. This factor cancels in the corresponding relation, so $c_{\mathbf e}=1$. For either displayed order-four generator the sum of the exponents in positions $2,3,4,5$ is $-2$ modulo four. Hence the target product is $\zeta^{-2}=1$. This proves \eqref{eq:compat} in every possible configuration, without assuming pairwise coprimality or square-freeness of all seven norms.

Since $\mathscr S\le768D_0$, \eqref{eq:normbound} gives
\[
1024N\ge s-(768D_0-1023)\sqrt s-256D_0.
\]
Indeed, after combining the two terms involving $\mathscr S$, its coefficient is $1-\sqrt s<0$, and $\kappa\ge1$. We obtain the following large-subfield criterion.
\begin{theorem}\label{thm:norm}
For the family \eqref{eq:family} with the Gold exponent and $r$ odd, suppose all four coefficients are nonzero. Take $\beta=A_0/(A_0-A_2)$ and $d_0=[K(\beta):K]$. If no $\sigma$-conjugate of $\beta$ equals $\beta-1$ and
\[
s=p^g\ge(6144d_0-254)^2,
\]
then $\delta_F\ge3$. In particular the exclusion is uniform in the nondegenerate parameters if $p\nmid r$ and $p^g\ge(6144r-254)^2$ (zero coefficients are covered by Lemma~\ref{lem:quarticbasic}).
\end{theorem}
Indeed the lower bound is positive at the stated threshold. In the translation case $G_3=G_1$ and $G_4=G_2$, so $R_2=1$ is incompatible with the required target character $\zeta=-1$. This is a structural failure of this particular fixed-subfield configuration, not evidence for APN functions.

\begin{remark}[An unrestricted two-mixed, one-same test]\label{rem:fullfield}
For finite verification one may use all $t\in\F_q^*$, put $u=\mathcal R(\beta(t+t^\sigma))$, $z=-1/2-u$, and compute $b=H_t(z)=H_t(z+1)$. The third candidate is $y=t\mathcal R(b/(\beta Q(t))-1)$. These identities follow from \eqref{eq:Ha}. When $\beta\notin K$ one may also put $w=u-\beta_0t$, obtaining $t=(w+w^\sigma)/(\beta-\beta_0)$ and $b=1/4-w^{2\sigma}+\beta(1-\beta)Q(t)$. The corresponding additive curve has $m$ poles of order $m+1$, geometric genus $1+(m^3+m^2-4m)/2$, but its unweighted rational point count is exactly $q+1$ by invertibility of $I+\sigma$. The latter does not imply cancellation on the additional Kummer character layers. The direct polar elimination of Subsection~\ref{sec:gold} avoids this cubic-order geometric budget.
\end{remark}

\section{Low-order Frobenius relations}\label{sec:cyclic}
The bounds in Subsections~\ref{sec:gold} and \ref{sec:norm} become less effective when the fixed field is small and $k/n$ is not small. A different approach is available along indices satisfying a low-order relation. In this section let
\begin{equation}\label{eq:lowrelation}
\ell k=jn+h,\qquad \ell\ge2,\quad 1\le j<\ell,\quad \gcd(j,\ell)=1,\quad h>0,
\end{equation}
where $P=p^h$. The use of $\ell$ in this section refers only to the order of the cyclic system, not to an auxiliary cohomology prime. On $\F_q$, $\sigma^\ell=\operatorname{Frob}_P$. A negative offset may be changed to a positive one by the output Frobenius normalization $k\mapsto n-k$. We establish an explicit bound for fixed $p,\ell,h$, uniform in the coefficients. It is not a bound uniform in unrestricted indices.

\subsection{A descent lemma}
The elementary descent step is essential. For equally sized coordinate blocks $B=(B_0,\ldots,B_{\ell-1})$, define
\[
J(B)=(B_1,\ldots,B_{\ell-1},B_0^P).
\]
A solution to $B^{p^k}=J(B)$ only implies $B\in\F_{q^j}$ by iteration. It need not be rational over $\F_q$ when $j>1$.
\begin{lemma}[Frobenius-root descent]\label{lem:descent}
Choose $u,v\in\mathbb Z$ with $1\le u<\ell$ and $uj-v\ell=1$, and put $a_0=uk-vn=(n+uh)/\ell$. Suppose $n>\ell h$. Then the coordinate map
\begin{equation}\label{eq:Psi}
\Psi(B)_t=\begin{cases}B_{t+\ell-u}^{p^{a_0-h}},&0\le t<u,\\
B_{t-u}^{p^{a_0}},&u\le t<\ell\end{cases}
\end{equation}
is a morphism of the ambient affine space with $\Psi^\ell=\operatorname{Frob}_q$. Its geometric fixed points are exactly the points in $\F_q$ satisfying $B^{p^k}=J(B)$.
\end{lemma}
\begin{proof}
The assumption on $n$ implies $a_0-h>0$. Because $\gcd(u,\ell)=1$, one full cycle traverses $u$ powers $p^{a_0-h}$ and $\ell-u$ powers $p^{a_0}$, giving the exponent $\ell a_0-uh=n$. On geometric points, let $A=J^{-1}\operatorname{Frob}_{p^k}$, with inverse Frobenius interpreted as a bijection. Then $A^\ell=\operatorname{Frob}_q^j$ and $\Psi=A^u\operatorname{Frob}_q^{-v}$. Bezout's identity gives $\Psi^j=A$. A fixed point of $\Psi$ is thus fixed by both $\operatorname{Frob}_q$ and $A$, and conversely such a point is fixed by $\Psi$.
\end{proof}

\subsection{The cyclic system for non-fixed-field coefficient ratios}\label{subsec:cycnf}
Suppose $\beta\notin K$. In Lemma~\ref{lem:elimination} replace the successive Frobenius images of $w$ by independent variables $W_0,\ldots,W_{\ell-1}$, extended formally by $W_{t+\ell}=W_t^P$. Put $\beta_t=\beta^{\sigma^t}$ for every integer $t$, and write
\[
H(X,Y)=\frac{X(1-Y)}{Y-X},\quad H_t=H(W_t,W_{t+1}),\quad A_t=H(W_{t+1},W_{t+2}).
\]
Set
\[
a_t=\frac{A_t+H_t+1}{\beta_t-\beta_{t-1}},\qquad
x_t=-\frac{\beta_{t-1}A_t+\beta_t(H_t+1)}{\beta_t-\beta_{t-1}}.
\]
The six endpoints at position $t$ are
\[
x_t,\quad x_t+1,\quad x_t+W_{t+1},\qquad x_t+a_t,\quad x_t+a_t+1,\quad x_t+a_t+W_{t+1}.
\] The five ratios $S_{t,\nu}$, $1\le\nu\le5$, are those of the last five endpoints to the first. We restrict to the open subset where the endpoint numerators and denominators are nonzero.

\begin{lemma}\label{lem:cycnf}
The $5\ell$ ratios $S_{t,\nu}$ are independent modulo fourth powers in $\barF(W_0,\ldots,W_{\ell-1})^*$. More precisely, there are prime divisors $D_{t,\nu}$ such that
\[
 v_{D_{t,\nu}}(S_{s,\mu})=\delta_{ts}\delta_{\nu\mu}
 \qquad(0\le t,s<\ell,\ 1\le\nu,\mu\le5).
\]
\end{lemma}
\begin{proof}
For $b,c$ satisfying $bc(b-1)(c-1)(b-c)\ne0$, define
\begin{align*}
E_0(b,c;X,Y,Z)&=b(X-1)(Y-Z)+c(X-Y)(Z-1),\\
E_1(b,c;X,Y,Z)&=bX(Y-Z)+cZ(X-Y),\\
E_2(b,c;X,Y,Z)&=(b-c)Y-bZ+cX.
\end{align*}
Put $B=\beta_t$, $C=\beta_{t-1}$, $X=W_t$, $Y=W_{t+1}$, $Z=W_{t+2}$, and use a star to mean that $(B,C)$ is replaced by $(B-1,C-1)$. Direct substitution in the six endpoints gives the common denominator
\[
\Delta_t=(B-C)(X-Y)(Y-Z)
\]
and the six numerators
\begin{align}
N_{t,0}&=-Y E_0(B,C;X,Y,Z),&
N_{t,1}&=-(Y-1)E_1(B,C;X,Y,Z),\\
N_{t,2}&=-Y(Y-1)E_2(B,C;X,Y,Z),&
N_{t,3}&=-Y E_0(B-1,C-1;X,Y,Z),\\
N_{t,4}&=-(Y-1)E_1(B-1,C-1;X,Y,Z),&
N_{t,5}&=-Y(Y-1)E_2(B-1,C-1;X,Y,Z).
\label{eq:cycnumerators}
\end{align}
Thus $S_{t,\nu}=N_{t,\nu}/N_{t,0}$.

For $\ell\ge3$, we first prove that the six $E$-polynomials are irreducible and pairwise nonassociate, including after the cyclic substitutions $W_{t+\ell}=W_t^P$. In this range $X=W_t$ remains unpowered. Regard the forms as polynomials in $X$. Their coefficient and constant terms are
\begin{align*}
E_0&=A_0X+D_0,&A_0&=b(Y-Z)+c(Z-1),&D_0&=-b(Y-Z)-cY(Z-1),\\
E_1&=A_1X+D_1,&A_1&=bY+(c-b)Z,&D_1&=-cYZ,\\
E_2&=cX+D_2,&D_2&=(b-c)Y-bZ.
\end{align*}
Here $\gcd(A_0,D_0)=1$: modulo $A_0$, one has
\[
D_0\equiv-\frac{c(b-c)}b(Z-1)^2\ne0.
\]
Also $\gcd(A_1,D_1)=1$, since $A_1$ is divisible by neither $Y$ nor $Z$, and $c$ is a unit. The same statements hold for $(b-1,c-1)$. Hence each $E_i$ is primitive and linear in $X$, and is irreducible over the polynomial ring in the other variables. The coprimality remains true after replacing either or both of $Y,Z$ by $P$-th powers: over the algebraically closed constant field, Frobenius substitution replaces every irreducible factor by its $P$-th power and creates no common prime factor.

For distinctness within one position, $E_0$ has a nonzero linear part, $E_1$ is homogeneous of degree two, and $E_2$ has degree one; thus the three are pairwise nonassociate. The same applies to the starred forms. A source form and a starred form of different indices have different degrees or different linear parts. For corresponding indices, compare the coefficient of $XZ$ in $E_0,E_1$ (which is $c-b\ne0$) or the coefficient of $Y$ in $E_2$ (which is $b-c\ne0$): proportionality would force the scalar to be one, and then the coefficient of $XY$ (for $E_0,E_1$) or of $Z$ (for $E_2$) would force $b=b-1$. Thus the six forms are pairwise nonassociate. None is a factor of $Y$, $Y-1$, $X-Y$, or $Y-Z$, by direct substitution; the same is true after the cyclic substitutions.

For $\ell\ge4$, the triples of coordinate indices underlying $(W_t,W_{t+1},W_{t+2})$ are distinct as $t$ varies, so the corresponding irreducible factors have different variable supports. For $\ell=3$, all triples have the same support, but the numbers of $P$-powered variables are respectively zero, one, and two for $t=0,1,2$. Every $E_i$ has nonzero partial derivative with respect to each of its three arguments. Hence the sets of variables with zero partial derivative distinguish the three positions. This proves that all $6\ell$ endpoint factors are pairwise distinct for $\ell\ge3$.

For $\ell=2$, write $Z=X^P$. The substitutions give $E_0=(X-1)\widetilde E_0$, $E_1=X\widetilde E_1$, and $E_2=\widetilde E_2$, up to nonzero constants; the same factorization holds for the starred forms. The factors $X$ and $X-1$ are coordinate-boundary factors and are excluded by the open conditions. The remaining prime components are the graphs $Y=e_i^{(b,c)}(X)$, where
\[
 e_1^{(b,c)}(X)=\frac{(b-c)X^P}{b-cX^{P-1}},\quad
 e_0^{(b,c)}(X)=1-e_1^{(b,c)}(1-X),\quad
 e_2^{(b,c)}(X)=\frac{bX^P-cX}{b-c}.
\]
The position-zero six graphs use $(b,c)=(B_0,C_0)$ and $(B_0-1,C_0-1)$, where $B_0=\beta_0$ and $C_0=\beta_{-1}$. The position-one six graphs use $(b,c)=(B_1,C_1)$ and $(B_1-1,C_1-1)$, where $B_1=\beta_1$ and $C_1=\beta_0$. All these pairs satisfy $bc(b-1)(c-1)(b-c)\ne0$. After clearing denominators the graph equations are primitive and linear in $Y$, hence irreducible. For a fixed admissible pair their expansions at $X=0$ are
\begin{align*}
 e_1^{(b,c)}(X)&=\frac{b-c}{b}X^P+O(X^{2P-1}),\\
 e_0^{(b,c)}(X)&=-\frac{c}{b-c}X-\frac{bc}{(b-c)^2}X^2+O(X^3),\\
 e_2^{(b,c)}(X)&=-\frac{c}{b-c}X+\frac{b}{b-c}X^P.
\end{align*}
Replacing $(b,c)$ by $(b-1,c-1)$ gives the starred graphs. Since $P\ge3$ and $b,c,b-1,c-1,b-c$ are nonzero, these expansions show that the six graphs at each position are distinct: $e_1$ has order $P$; the linear coefficients distinguish each graph from its starred counterpart; and the nonzero quadratic coefficient distinguishes $e_0$ from $e_2$ and their starred analogues. Each $e_i^{(b,c)}$ has a simple zero or pole, so it is not a $p$-th power in $\barF(X)$. The position-one graph equations are
\[
X^P=e_i^{(B_1,C_1)}(Y)
\quad\hbox{or}\quad
X^P=e_i^{(B_1-1,C_1-1)}(Y).
\]
They are irreducible because the right sides are not $p$-th powers in $\barF(Y)$; a simple zero or pole forces the purely inseparable degree to be $P$. Their partial derivative with respect to $X$ is zero, whereas the partial derivative with respect to $X$ of each position-zero graph equation is nonzero. Thus no position-one graph coincides with a position-zero graph. Finally, direct subtraction gives
\[
 e_1^{(b,c)}(X)-X=\frac{b(X^P-X)}{b-cX^{P-1}},\quad
 e_1^{(b,c)}(X)-X^P=\frac{cX^P(X^{P-1}-1)}{b-cX^{P-1}},
\]
\[
 e_2^{(b,c)}(X)-X=\frac{b(X^P-X)}{b-c},\quad
 e_2^{(b,c)}(X)-X^P=\frac{c(X^P-X)}{b-c}.
\]
The corresponding assertions for $e_0$ follow from $e_0(X)=1-e_1(1-X)$. Thus none of the graphs is contained in a denominator divisor $Y=X$ or $Y=X^P$, and none is a coordinate-boundary component because the graph functions are nonconstant and are not identically $0$ or $1$. The same checks apply to the starred functions and to the position-one pair $(B_1,C_1)$.

For every $t$ and $1\le\nu\le5$, choose $D_{t,\nu}$ to be the graph component of the corresponding $E$-factor in $N_{t,\nu}$ (for $\ell=2$, after removing the coordinate factors $W_t$ and $W_t-1$ just described). The preceding argument shows that it occurs with multiplicity one, is not a factor of $N_{t,0}$, and occurs in none of the other five numerators at any position. Therefore
\[
 v_{D_{t,\nu}}(S_{s,\mu})=\delta_{ts}\delta_{\nu\mu}.
\]
The valuation matrix, with rows ordered by $(t,\nu)$ and columns by $(s,\mu)$, is exactly $I_{5\ell}$. This proves the asserted independence and, in particular, the exact Kummer degree $4^{5\ell}$.
\end{proof}

\subsection{Residual mixed intersections on the Frobenius diagonal}
The valuation argument above takes place on the full $\ell$-dimensional cyclic base. We record a separate calculation on its Frobenius-diagonal locus for two mixed endpoint pairs. This calculation is not used to change the Kummer degree or the complete-intersection estimate in the trace argument below.

\begin{proposition}\label{prop:diagonal-mixed}
Let $\ell\ge3$, put $\rho=p^k$, and let $b,c\in\barF$ satisfy
\[
 c^\rho=b,\qquad bc(b-1)(c-1)(b-c)\ne0,
 \qquad b\ne\tfrac12.
\]
On the Frobenius diagonal write
\[
 W_0=X,\qquad W_1=X^\rho,\qquad W_2=X^{\rho^2},
 \qquad L=X^\rho-X,\qquad \theta=L^{\rho-1}.
\]
Set
\[
 U=b\theta+c,\qquad V=(b-1)\theta+c-1,
 \qquad \mathcal S=L(1+\theta),
\]
and define the six reduced endpoint factors
\begin{align*}
 F_1&=UX+c\mathcal S,& F_0&=F_1-U,& F_2&=U,\\
 F_1^*&=VX+(c-1)\mathcal S,& F_0^*&=F_1^*-V,& F_2^*&=V.
\end{align*}
On this diagonal, $W_1=X+L$ and $W_2=X+L+L^\rho$; substitution in the endpoint forms of the preceding proof gives $E_0=-LF_0$, $E_1=-LF_1$, $E_2=-LF_2$, and the analogous identities for the starred forms. Then, on the locus $L\ne0$, the two mixed systems
\[
 F_1=F_0^*=0,
 \qquad\text{and}\qquad
 F_0=F_1^*=0
\]
have no solutions in $\barF$.
\end{proposition}

\begin{proof}
Put
\[
 \alpha=c^{\rho-1},\qquad \gamma=(c-1)^{\rho-1},
 \qquad A=\alpha^\rho,\qquad J=\gamma^\rho,
 \qquad \kappa=\frac{c-1}{1-\alpha}.
\]
Since $c^\rho=b$, we have
\[
 U=c(1+\alpha\theta),\qquad
 V=(c-1)(1+\gamma\theta),\qquad
 c-b=c(1-\alpha).
\]
The hypotheses imply $\alpha\ne1$, $A\ne1$, and $\kappa\ne0$.

At a common zero, $1+\theta\ne0$. Indeed, if $\theta=-1$, then $\mathcal S=0$ and $U=c(1-\alpha)\ne0$. In the first system $F_1=0$ would force $X=0$, and in the second system $F_0=0$ would force $X=1$. Either conclusion contradicts $L=X^\rho-X\ne0$.

First consider $F_1=F_0^*=0$. These equations are
\[
 UX+c\mathcal S=0,
 \qquad V(X-1)+(c-1)\mathcal S=0.
\]
Eliminating $X$ gives
\[
 \mathcal S\bigl((c-1)U-cV\bigr)=UV.
\]
A direct calculation yields
\[
 (c-1)U-cV=(c-b)\theta.
\]
Consequently
\begin{equation}\label{eq:diag-mixed-cross}
 UV=(c-b)L^\rho(1+\theta).
\end{equation}
For the second system, $F_0=F_1^*=0$ is equivalent to
\[
 U(X-1)+c\mathcal S=0,
 \qquad VX+(c-1)\mathcal S=0,
\]
and the same elimination gives
\begin{equation}\label{eq:diag-mixed-cross-minus}
 UV=-(c-b)L^\rho(1+\theta).
\end{equation}
Thus the two cases differ only by a sign.

Since
\[
 UV=c(c-1)(1+\alpha\theta)(1+\gamma\theta),
\]
equations \eqref{eq:diag-mixed-cross}--\eqref{eq:diag-mixed-cross-minus} imply
\[
 L=\pm\frac{\kappa(1+\alpha\theta)(1+\gamma\theta)}
 {\theta(1+\theta)}.
\]
Here $\theta(1+\theta)\ne0$: the first factor follows from $L\ne0$, and the second was proved above. The denominator $1+\alpha\theta$ is also nonzero at a common zero: if $U=0$, either of the defining equations containing $F_1$ or $F_0$ forces $\mathcal S=0$, hence $\theta=-1$; together with $U=c(1+\alpha\theta)=0$ this would give $\alpha=1$, a contradiction.

For either mixed system, its first equation gives respectively
\[
 X=-Z_0\quad\text{or}\quad X=1-Z_0,
 \qquad Z_0=\frac{L(1+\theta)}{1+\alpha\theta}.
\]
Because $\rho$ is odd, both cases give
\[
 X^\rho-X=Z_0-Z_0^\rho=L.
\]
Using $L^\rho=L\theta$ and $A=\alpha^\rho$, this is equivalent to
\[
 \frac{1+\theta}{1+\alpha\theta}
 -\frac{\theta(1+\theta^\rho)}{1+A\theta^\rho}=1.
\]
After cross-multiplication and cancellation of $\theta\ne0$, we obtain the common necessary condition
\begin{equation}\label{eq:diag-D}
 D(\theta):=\alpha(1+\theta)
 +(1-A+\alpha A)\theta^\rho
 +\alpha\theta^{\rho+1}=0.
\end{equation}
Raising the displayed formula for $L$ to the even power $\rho-1$ and using $L^{\rho-1}=\theta$ gives the second necessary condition
\begin{equation}\label{eq:diag-H}
 H(\theta):=\bigl(\kappa(1+\alpha\theta)(1+\gamma\theta)\bigr)^{\rho-1}
 -\theta^\rho(1+\theta)^{\rho-1}=0.
\end{equation}
We now prove that $D$ and $H$ have no common root.

Write
\[
 B=1-A+\alpha A,
 \qquad Q=B+\alpha\theta.
\]
Then $D=\alpha(1+\theta)+Q\theta^\rho$, and the identity
\begin{equation}\label{eq:diag-D-factor}
 D(\theta)=(1+\alpha\theta)G(\theta),
 \qquad
 G(\theta)=\alpha+(1-\alpha)
 \sum_{j=1}^{\rho-1}(-1)^{j-1}\alpha^j\theta^j+\theta^\rho
\end{equation}
follows by multiplication. In particular,
\[
 G(-\alpha^{-1})=\frac{(\alpha-1)^\rho}{\alpha^\rho}
 =\frac{A-1}{A}\ne0.
\]
Thus $D$ has the factor $1+\alpha\theta$, but its root $\theta=-\alpha^{-1}$ is not a root of $G$. At this root, $H(\theta)=-\theta^\rho(1+\theta)^{\rho-1}\ne0$, since $\alpha\ne1$. Also,
\[
 D(0)=\alpha\ne0,
 \qquad D(-1)=(A-1)(1-\alpha)\ne0.
\]

It remains to consider a root of $G$. On $D=0$ we have
\begin{align}
 Q(1+\theta^\rho)&=(1-\alpha)(1-A),\label{eq:diag-id1}\\
 Q(1+A\theta^\rho)&=(1-A)(1+\alpha\theta),\label{eq:diag-id2}\\
 Q(1+J\theta^\rho)&=Q-\alpha J(1+\theta).
 \label{eq:diag-id3}
\end{align}
These follow by substituting $Q\theta^\rho=-\alpha(1+\theta)$. Since $D(0)D(-1)\ne0$, a root of $D$ has $\theta\ne0,-1$; moreover $Q\ne0$, as $Q=0$ in $D=0$ would force $\theta=-1$. If $1+\gamma\theta=0$, then $H(\theta)=-\theta^\rho(1+\theta)^{\rho-1}\ne0$. Hence, at any possible common root under consideration, all factors used below are nonzero.

Using Frobenius, namely
\[
 (1+\alpha\theta)^\rho=1+A\theta^\rho,
 \quad (1+\gamma\theta)^\rho=1+J\theta^\rho,
 \quad (1+\theta)^\rho=1+\theta^\rho,
\]
identities \eqref{eq:diag-id1}--\eqref{eq:diag-id3} give
\begin{align*}
 &(1+\alpha\theta)^{\rho-1}(1+\gamma\theta)^{\rho-1}
 =\frac{(1-A)(Q-\alpha J(1+\theta))}
 {Q^2(1+\gamma\theta)},\\
 &\theta^\rho(1+\theta)^{\rho-1}
 =-\frac{\alpha(1-\alpha)(1-A)}{Q^2}.
\end{align*}
Also $\kappa^{\rho-1}=\gamma/(1-\alpha)^{\rho-1}$ and
$(1-\alpha)^\rho=1-A$. Substitution in \eqref{eq:diag-H} yields, on $D=0$,
\begin{equation}\label{eq:diag-H-reduction}
 (1-\alpha)^{\rho-1}Q^2(1+\gamma\theta)H(\theta)
 =(1-A)R(\theta),
\end{equation}
where
\[
 R(\theta)=C_0+C_1\theta,
\]
with
\[
 C_0=(1-A)(\alpha+\gamma)+\alpha\gamma(A-J),
 \qquad C_1=\alpha\gamma(2-A-J).
\]

The relations $b=c^\rho$, $A=b^{\rho-1}$ and $J=(b-1)^{\rho-1}$ now simplify these coefficients. Indeed,
\[
 C_0-\gamma(2-A-J)
 =\frac{c-b}{c(c-1)}
 \bigl(1-bA+(b-1)J\bigr)=0,
\]
because $bA=b^\rho$ and $(b-1)J=(b-1)^\rho=b^\rho-1$. Furthermore,
\[
 (b-1)(2-A-J)=-(2b-1)(A-1).
\]
It follows that
\begin{equation}\label{eq:diag-C01}
 C_0=-\frac{(2b-1)(A-1)}{c-1},
 \qquad C_1=\alpha C_0.
\end{equation}
Both coefficients are nonzero by the parameter assumptions. In particular,
\[
 R(\theta)=C_0(1+\alpha\theta).
\]
For a root of $G$, the factor $1+\alpha\theta$ is nonzero by \eqref{eq:diag-D-factor}; hence $R(\theta)\ne0$. Equation \eqref{eq:diag-H-reduction} therefore rules out $H(\theta)=0$. This proves
\[
 \gcd(D,H)=1\quad\text{in }\barF[\theta].
\]

For completeness, the corresponding resultant certificate is explicit. Define
\[
 \mathscr S(c)=C_1^\rho G(-C_0/C_1).
\]
Expanding $G$ gives
\[
 \mathscr S(c)=\alpha C_1^\rho-C_0^\rho
 -(1-\alpha)\sum_{j=1}^{\rho-1}
 \alpha^jC_0^jC_1^{\rho-j}.
\]
Since $C_1=\alpha C_0$, we have $-C_0/C_1=-1/\alpha$ and
\[
 \mathscr S(c)=(A-1)C_0^\rho
 =-\frac{(A-1)^{\rho+1}(2b-1)^\rho}{b-1}\ne0.
\]
Thus the resultant of $G$ and $R$ is nonzero for every allowed parameter, not merely for generic $c$.

The boundary condition $C_1=\gamma C_0$ is also impossible. In fact,
\[
 C_1-\gamma C_0=(\alpha-\gamma)C_0
 =-\frac{(c-b)(2b-1)(A-1)}{c(c-1)^2}\ne0.
\]
This separately excludes the apparent candidate $\theta=-1/\gamma$ in the linear-root test. The proof of the proposition is complete.
\end{proof}

\begin{remark}
Proposition~\ref{prop:diagonal-mixed} proves the absence of the two residual mixed intersections on the Frobenius diagonal. By itself it does not assert that the restrictions of all five Kummer classes to the one-dimensional diagonal are independent: that stronger statement would also require a complete simple-valuation certificate for the restricted ratios. The Kummer degree $4^{5\ell}$ used in the point-count argument remains the ambient degree established by Lemma~\ref{lem:cycnf}.
\end{remark}

\subsection{The cyclic system for fixed-field ratios}\label{subsec:cycf}
Now let $\beta\in K\setminus\{0,1,1/2\}$ and orient the pair so that $\beta\ne2$. Because $\beta^P=\beta$, equation \eqref{eq:addcurve} has the cyclic form
\begin{equation}\label{eq:cycadd}
Y_t+Y_{t+1}=\frac{1}{4\beta T_tT_{t+1}}-\beta\quad(0\le t<\ell),
\qquad (T_\ell,Y_\ell)=(T_0^P,Y_0^P).
\end{equation}
Use the six endpoints \eqref{eq:fixedends} at each position, and five ratios of the last five to the first as before. We require $T_t$ and all six endpoints to be nonzero.
For $\ell=2$, solving the two cyclic equations explicitly gives
\begin{equation}\label{eq:cyc2}
T_1=\frac{T-T^P}{4\beta T^{P+1}(Y^P-Y)},\qquad
Y_1=\frac{T^PY^P-TY}{T-T^P}-\beta,
\qquad (T,Y)=(T_0,Y_0).
\end{equation}
\begin{lemma}\label{lem:cycf}
The base system \eqref{eq:cycadd}, with $T_t\ne0$, is geometrically irreducible of dimension $\ell$. The $5\ell$ endpoint ratios are independent modulo fourth powers in its geometric function field. More precisely, there are prime divisors $D_{t,\nu}$ with
\[
 v_{D_{t,\nu}}(S_{s,\mu})=\delta_{ts}\delta_{\nu\mu}.
\]
\end{lemma}
\begin{proof}
Write $b_t=T_t^{-1}$ and $c=1/(4\beta)$. Successive substitution in \eqref{eq:cycadd} gives
\begin{equation}\label{eq:cycadd2}
Y_0^P-(-1)^\ell Y_0=
\sum_{t=0}^{\ell-1}(-1)^{\ell-1-t}(cb_tb_{t+1}-\beta),
\qquad b_\ell=b_0^P.
\end{equation}
The coefficient of $b_i$ in the right side, for $1\le i<\ell$, is a nonzero scalar multiple of $b_{i+1}-b_{i-1}$ (with $b_\ell=b_0^P$). The two neighbouring rational functions are distinct, including when $\ell=2$. Thus the right side has a simple pole at $T_i=0$. If $v$ is a valuation above this pole and $e$ its ramification index, then the equation gives $P v(Y_0)=-e$. Hence $P\mid e$; since the extension degree is at most $P$, it has degree exactly $P$. The polynomial is separable because its derivative in $Y_0$ is $-(-1)^\ell\ne0$. This proves geometric irreducibility and shows that the base is a finite étale cover of the $T$-torus, of dimension $\ell$.

For $\ell\ge3$, one may also use $Y_0,\ldots,Y_{\ell-1}$ as a transcendence basis. Put
\[
d_t=Y_t+Y_{t+1}+\beta\quad(0\le t<\ell-1),\qquad
d_{\ell-1}=Y_{\ell-1}+Y_0^P+\beta.
\]
The equations $b_tb_{t+1}=d_t/c$ yield
\begin{equation}\label{eq:cycmult}
b_0^{P-(-1)^\ell}=c^{-\sum_t(-1)^{\ell-1-t}}
\prod_{t=0}^{\ell-1}d_t^{(-1)^{\ell-1-t}}.
\end{equation}
(The displayed constant is nonzero and has no effect on valuations.) The $d_t$ are distinct irreducible linear polynomials, each with multiplicity one; the last is linear in $Y_{\ell-1}$. Since the exponent $P-(-1)^\ell$ is prime to $p$ and each $d_t$ has valuation $1$ or $-1$ at its own support, the Kummer equation has the stated degree and gives the same geometrically irreducible base.

We now construct the exclusive divisors. For $1\le\nu\le3$, let $D_{t,\nu}$ be a component of the divisor where the corresponding linear endpoint among
\[
-\tfrac12-\beta T_t,\quad \tfrac12-\beta T_t,\quad
-\tfrac12+(1-\beta)T_t,\quad \tfrac12+(1-\beta)T_t
\]
vanishes, omitting the first (denominator) endpoint. These are the three roots
\[
T_t=\frac1{2\beta},\qquad
T_t=\frac1{2(1-\beta)},\qquad
T_t=-\frac1{2(1-\beta)}.
\]
They are nonzero and distinct from the denominator root $-1/(2\beta)$ because $\beta\notin\{0,1,1/2\}$. The map from the base to the $T$-torus is finite étale. After fixing one such $T_t$, the specialized additive equation remains irreducible of degree $P$: choose $i\ne t$ in $\{1,\ldots,\ell-1\}$; at $T_i=0$ its right side still has a simple pole, since at least one of $b_{i-1},b_{i+1}$ remains free. The same valuation argument applies. Hence the chosen linear endpoint has valuation one, while all other linear endpoints are nonzero generically. No $Y_j$ is identically $0$ or $-1$, because each is $\pm Y_0$ plus an element of the rational base field and $Y_0$ has degree $P>1$ over that field. Thus the two $Y$-endpoints at every position are nonzero at the generic point of this divisor.

For $\nu=4,5$, take respectively a component of $Y_t=0$ and $Y_t=-1$. After either specialization, every $d_i$ in \eqref{eq:cycmult} is a nonzero polynomial, and their remaining prime supports are distinct: each is supported on its own adjacent pair of free $Y$-variables, with the final term involving $Y_0^P$ when appropriate. Thus the right side of \eqref{eq:cycmult} is a unit at the generic point of the divisor $Y_t=0$ or $-1$. The Kummer cover is étale there, so the chosen $Y$-endpoint has valuation one. The recurrence $b_ib_{i+1}=d_i/c$ shows that every $b_i$ is a unit there. Moreover each $b_i$ is nonconstant, since its power is a product with nonzero exponents on the distinct supports of the $d_j$. Hence every linear endpoint is nonzero generically. All other $Y$-endpoints are also nonzero. This proves that the five selected divisors at each position give exclusive simple zeros for the five numerator endpoints.

For $\ell=2$ the base is rational, and the formulas \eqref{eq:cyc2} give coordinates $(T,Y)=(T_0,Y_0)$. At position zero choose the five divisors
\[
T=\frac1{2\beta},\quad T=\frac1{2(1-\beta)},\quad
T=-\frac1{2(1-\beta)},\quad Y=0,\quad Y=-1.
\]
Each is irreducible, and on it the corresponding numerator endpoint has a simple zero while the other five endpoints at position zero are nonzero. On the first three divisors, $T_1$ has a simple zero and $Y_1$ a simple pole, with
\[
T_1Y_1=\frac1{4\beta T}-T_1(\beta+Y)
\]
a nonzero unit. Thus all six endpoints at position one are units. On $Y=0$ and $Y=-1$, $T_1$ has a simple pole and $Y_1$ specializes respectively to $-\beta$ and $1-\beta$; both $Y_1$ and $Y_1+1$ are nonzero because $\beta\notin\{0,1,2\}$. Consequently all six position-one endpoints have the same pole order $-1$, so their five ratios to the first endpoint have valuation zero on these divisors.

The cyclic shift
\[
\tau(T_0,T_1,Y_0,Y_1)=(T_1,T_0^P,Y_1,Y_0^P)
\]
extends to the natural compactification of the rational base surface, is finite radicial there, preserves that compactification, and satisfies $\tau^2=\operatorname{Frob}_P$. It obeys $\tau^*S_{0,\nu}=S_{1,\nu}$ and $\tau^*S_{1,\nu}=S_{0,\nu}^P$. The preimage of each of the five position-zero divisors is the corresponding position-one divisor; the pullback multiplicity is one, since the defining coordinate is $T_1-\rho$, $Y_1$, or $Y_1+1$, not a $P$-th power. The unit calculations above then show that the position-one divisors give the other five rows of the valuation matrix. Thus, also for $\ell=2$, the full valuation matrix is $I_{10}$.

In all cases the rows $D_{t,\nu}$ give the identity valuation matrix. The five ratios at all $\ell$ positions are therefore independent modulo fourth powers, and the associated Kummer extension has degree exactly $4^{5\ell}$.
\end{proof}

\subsection{An explicit trace estimate}
We recall the following useful consequence of the compactly supported trace formula for contracting correspondences. The contraction condition is included in the statement; the identity $\Psi^\ell=\operatorname{Frob}_q$ alone is not used as a substitute for it.
\begin{lemma}\label{lem:trace}
Let $\mathcal X$ be a smooth geometrically irreducible affine variety of dimension $\ell$ over $\F_q$, embedded as a closed subvariety of an affine coordinate-block space. Suppose the map $\Psi$ in \eqref{eq:Psi} preserves $\mathcal X$, and put $a=a_0-h>0$. Then
\begin{equation}\label{eq:tracebound}
\big|\#\Fix(\Psi|_{\mathcal X})-q\big|
\le (B_c(\mathcal X)-1)q^{1-1/(2\ell)},
\end{equation}
where $B_c(\mathcal X)=\sum_i\dim H_c^i(\mathcal X_{\bar\F},\mathbb Q_\lambda)$ and $\lambda\ne p$.
\end{lemma}
\begin{proof}
Write the ambient coordinate map as
\[
\Psi(z)_i=z_{\pi(i)}^{p^{e_i}},\qquad e_i\in\{a_0-h,a_0\},
\]
where $\pi$ is the cyclic block permutation. In particular $e_i\ge a\ge1$. Let $\overline{\mathcal X}$ be the closure in $(\PP^1)^N$, and let $\mathcal B$ be the scheme-theoretic coordinate boundary, namely the restriction to $\overline{\mathcal X}$ of the union of the coordinate hyperplanes at infinity. The map extends to $(\PP^1)^N$, preserves $\overline{\mathcal X}$, and preserves $\mathcal B$, since a coordinate is infinite after applying $\Psi$ exactly when its permuted source coordinate was infinite.

We verify contraction in local parameters. At a point of $\mathcal B$, let $I$ be the set of coordinates that are infinite and write $u_i=1/z_i$ for $i\in I$. Locally the coordinate-boundary ideal is generated by $g=\prod_{i\in I}u_i$. At the image point the infinite-coordinate set is $\pi^{-1}(I)$, and
\[
\Psi^*u_i=u_{\pi(i)}^{p^{e_i}}.
\]
Consequently the pullback of a local generator of the boundary ideal is divisible by $g^{p^a}$. This proves the scheme-theoretic inclusion
\[
\Psi^*\mathcal I_{\mathcal B}\subseteq\mathcal I_{\mathcal B}^{\,p^a}.
\]
This is stronger than setwise invariance and is the required boundary-contraction condition.

At an interior fixed point $x$, put $v_i=z_i-x_i$. Since $x_i=x_{\pi(i)}^{p^{e_i}}$, one has
\[
\Psi^*v_i=v_{\pi(i)}^{p^{e_i}}\in\mathfrak m_x^{p^a}.
\]
Thus $d\Psi_x=0$. As $\mathcal X$ is smooth, the graph of $\Psi$ meets the diagonal transversely at each fixed point, with local intersection multiplicity one. The fixed locus is finite because $\Psi^\ell=\operatorname{Frob}_q$. The contracting-correspondence trace formula of Varshavsky \cite{Varshavsky}, applied to the extension by zero of the constant sheaf from $\mathcal X$, therefore has zero boundary local terms and local term one at every interior fixed point. Hence
\[
\#\Fix(\Psi)=\sum_{i=0}^{2\ell}(-1)^i
\operatorname{Tr}\big(\Psi^*\mid H_c^i(\mathcal X_{\bar\F},\mathbb Q_\lambda)\big).
\]

If $\mu$ is an eigenvalue of $\Psi^*$ in degree $i$, then $\mu^\ell$ is an eigenvalue of $q$-Frobenius in that degree. Deligne's weight bound \cite{Deligne} gives $|\mu|\le q^{i/(2\ell)}$. The top compactly supported cohomology is one-dimensional, since $\mathcal X$ is smooth and geometrically irreducible. Moreover $\Psi$ is finite and surjective (its $\ell$-th power is Frobenius), and
\[
(\deg\Psi)^\ell=\deg(\operatorname{Frob}_q)=q^\ell,
\]
so $\deg\Psi=q$. Its trace on $H_c^{2\ell}$ is therefore $q$. Every remaining eigenvalue has absolute value at most $q^{1-1/(2\ell)}$. Summing their absolute values proves \eqref{eq:tracebound}.
\end{proof}

\subsection{Application to the cyclic Kummer cover}
Choose constants $c_\nu\in\F_q^*$ whose quartic characters are the desired five values (for the non-fixed-field configuration the values are $(1,1,\zeta,\zeta,\zeta)$; for the fixed-field configuration they are $(1,\zeta,\zeta,\zeta,\zeta)$). At position $t$ impose
\begin{equation}\label{eq:cyckummer}
 c_{\nu,t}L_{t,\nu}^4N_{t,0}-N_{t,\nu}=0,
 \qquad c_{\nu,t}=c_\nu^{\sigma^t},\quad 1\le\nu\le5,
\end{equation}
where in the non-fixed-field case the $N_{t,i}$ are given by \eqref{eq:cycnumerators}; in the fixed-field case replace $N_{t,i}$ by the six endpoints $E_{t,i}$ in \eqref{eq:fixedends}. These are exactly the cleared-denominator equations $L_{t,\nu}^4=S_{t,\nu}/c_{\nu,t}$.

For the non-fixed-field system put
\[
D_t^{\mathrm{nf}}=\Delta_t\prod_{i=0}^5N_{t,i},
\qquad U_tD_t^{\mathrm{nf}}-1=0.
\]
For the fixed-field system put
\[
D_t^{\mathrm f}=T_t\prod_{i=0}^5E_{t,i},
\qquad U_tD_t^{\mathrm f}-1=0.
\]
Thus the inverse equations impose exactly the required open conditions: all common denominators and all six endpoints are nonzero. The affine varieties so defined are finite étale Kummer covers of the corresponding base open sets. Lemmas~\ref{lem:cycnf} and \ref{lem:cycf} show that their geometric function-field extensions have degree exactly $4^{5\ell}$; in particular they are geometrically irreducible and have dimension $\ell$. The inverse variables are uniquely determined by the displayed equations, so they introduce no extra components.

We next verify Frobenius invariance equation by equation. Write $\beta_t=\beta^{\sigma^t}$ and $C_t=\beta_{t-1}$. For the non-fixed-field equations, the coefficients in position $t$ are $(\beta_t,C_t,c_{\nu,t})$. Applying $p^k$-Frobenius to these coefficients gives
\[
(\beta_{t+1},\beta_t,c_{\nu,t+1}).
\]
The block shift $J(B)=(B_1,\ldots,B_{\ell-1},B_0^P)$ puts the variables from position $t+1$ into position $t$. Hence, for $0\le t<\ell-1$, the position-$t$ endpoint, Kummer, and inverse equations of the $p^k$-coefficient twist, evaluated at $J(B)$, are exactly the original position-$(t+1)$ equations. At the last position use
\[
\beta_\ell=\beta_0^P,\quad \beta_{\ell-1}=\beta_{-1}^P,
\quad c_{\nu,\ell}=c_{\nu,0}^P,
\quad W_{t+\ell}=W_t^P.
\]
The last-position endpoint numerators and denominator are therefore the $P$-th powers of the position-zero ones; the Kummer equation is the $P$-th power of the position-zero Kummer equation, and the same is true of the inverse equation. Thus $J$ maps the variety onto its $p^k$-coefficient twist. Coordinatewise $p^k$-Frobenius maps the variety to the same twist. Consequently $A=J^{-1}\operatorname{Frob}_{p^k}$ preserves the variety on geometric points.

In the fixed-field case, $\beta\in K$ and $g\mid h$, so $\beta^P=\beta$ and $\beta^{p^k}=\beta$. The position-$t$ additive equation is
\[
4\beta T_tT_{t+1}(Y_t+Y_{t+1}+\beta)-1=0,
\]
with $(T_\ell,Y_\ell)=(T_0^P,Y_0^P)$. Under $J$, the equation at $t<\ell-1$ becomes the old equation at $t+1$, while the last equation becomes the $P$-th power of the old equation at $t=0$. The six endpoint equations and the five Kummer equations have the same shift property; at the last position the constants satisfy $c_{\nu,\ell}=c_{\nu,0}^P$. The inverse equation $U_tT_t\prod_iE_{t,i}-1=0$ is shifted in exactly the same way, and at the cyclic boundary is the $P$-th power of the position-zero inverse equation. Hence $J$ again maps the variety onto its coefficient twist, and $A=J^{-1}\operatorname{Frob}_{p^k}$ preserves it.

The variety is defined over $\F_q$, so $\operatorname{Frob}_q$ also preserves it. Since $\Psi=A^u\operatorname{Frob}_q^{-v}$ on geometric points, Lemma~\ref{lem:descent} shows that the positive-power morphism $\Psi$ preserves the variety and that its fixed points are exactly the legal cyclic solutions over $\F_q$. In particular, any such fixed point supplies the required three differential solutions.

We bound the Betti sum using the affine complete-intersection bound of Wan and Zhang \cite[Theorem 1.2.1]{WanZhang}: if $X\subseteq\A^N$ is defined by $R$ equations of degrees at most $D$ and has dimension $N-R$, then $B_c(X)\le\binom{N-1}{R-1}(D+1)^N$. The following explicit presentations avoid any assumption of generic smoothness of a projective compactification.

For the non-fixed-field system, each position has one variable $W_t$, five Kummer variables $L_{t,\nu}$, and one inverse variable $U_t$. Thus $N=7\ell$ and there are $R=6\ell$ equations. From \eqref{eq:cycnumerators}, each $N_{t,i}$ has degree at most $3P$, while $\Delta_t$ has degree at most $2P$. Hence the inverse equation $U_t\Delta_t\prod_iN_{t,i}-1=0$ has degree at most $20P+1$, and each Kummer equation has degree at most $3P+4$. In particular the uniform choice $D=21P+1$ is valid.

For the fixed-field system, each position has two base variables $T_t,Y_t$, five Kummer variables and one inverse variable, so $N=8\ell$ and $R=7\ell$. The cyclic additive equation after multiplication by $4\beta T_tT_{t+1}$ has degree at most $2P+1$ (the maximum occurs at the cyclic boundary). The six endpoints have degrees $1,1,1,1,2,2$, so $T_t\prod_iE_{t,i}$ has degree at most nine and the inverse equation has degree at most ten. Each cleared Kummer equation has degree at most six. Since $P\ge3$, the conservative choice $D=\max(3P,10)$ dominates all these degrees. In both presentations the dimension is $N-R=\ell$, as proved above; hence the equations define complete intersections of the required codimension. Define
\begin{equation}\label{eq:Ccyc}
\begin{aligned}
C_{\mathrm{nf}}(p,\ell,h)&=\binom{7\ell-1}{6\ell-1}(21p^h+2)^{7\ell},\\
C_{\mathrm f}(p,\ell,h)&=\binom{8\ell-1}{7\ell-1}(\max(3p^h,10)+1)^{8\ell},\\
C(p,\ell,h)&=\max(C_{\mathrm{nf}}(p,\ell,h),C_{\mathrm f}(p,\ell,h)).
\end{aligned}
\end{equation}
The explicit equation lists above do not increase either the number of variables or the degree bounds used in the original estimate. Thus the same constants $C_{\mathrm{nf}},C_{\mathrm f}$, and $C$ remain valid. Lemma~\ref{lem:trace} now yields
\begin{equation}\label{eq:cycpositive}
\#\Fix(\Psi|_{\mathcal X})\ge q-C(p,\ell,h)q^{1-1/(2\ell)}.
\end{equation}
\begin{theorem}\label{thm:cyclic}
Suppose the Gold exponent and the parameters of \eqref{eq:family} satisfy the hypotheses of Theorem~\ref{thm:gold}, apart from its size condition. After possibly replacing $k$ by $n-k$ and $j$ by $\ell-j$, assume that $\ell,j,h$ satisfy \eqref{eq:lowrelation}. If
\begin{equation}\label{eq:cycbound}
n>\ell h,\qquad p^n>C(p,\ell,h)^{2\ell},
\end{equation}
then $\delta_F\ge3$.
\end{theorem}
\begin{proof}
As noted, output Frobenius allows a positive offset; after this transformation the four branch coefficients are raised to the corresponding Frobenius power, preserving their nonzero and nonproportional conditions. For the family \eqref{eq:family}, choose the pair $(A_0,A_2)$, which is nonzero and not equal up to sign by the parameter restrictions. This pair has class indices $0$ and $2$, so $\zeta=\iota^{0-2}=-1$; the non-fixed-field target is therefore $(1,1,-1,-1,-1)$ and the fixed-field target is $(1,-1,-1,-1,-1)$. In the fixed-field case, if the resulting ratio $\beta$ equals $2$, interchange $A_0,A_2$, replacing $\beta$ by $1-\beta$; the target $\zeta=-1$ is unchanged and the oriented ratio is not $2$. Use the non-fixed-field or fixed-field cyclic cover as appropriate. Inequality \eqref{eq:cycbound} makes \eqref{eq:cycpositive} positive. A fixed point descends to $\F_q$ by Lemma~\ref{lem:descent}; its Kummer coordinates impose the desired quartic pattern, and the corresponding construction in Subsection~\ref{sec:gold}, together with Lemma~\ref{lem:cycnf} or Lemma~\ref{lem:cycf} as appropriate, gives three distinct solutions.
\end{proof}
\begin{corollary}\label{cor:nearhalf}
For fixed $p,\ell,j,h$ satisfying the assumptions of Theorem~\ref{thm:cyclic}, every sufficiently large admissible $n$ with $|\ell k-jn|=h$ yields no APN function in the nondegenerate family \eqref{eq:family}. In particular, this covers the fixed-offset layers near $n/2,n/3,2n/5$ and other fixed rational fractions of $n$. For $p=5,\ell=2,h=1$ it suffices to take odd $n\ge175$.
\end{corollary}
For the numerical example, $C_{\mathrm{nf}}=78\cdot107^{14}$ dominates $C_{\mathrm f}=105\cdot16^{16}$, and $4\log_5 C_{\mathrm{nf}}<175$. The constants in \eqref{eq:Ccyc} are deliberately general and should not be interpreted as near-optimal classification thresholds.

\begin{remark}[A remaining cohomological opportunity]
The cover has geometric deck group $(\mu_4)^{5\ell}$. The block permutation and Frobenius powers induce an action on its characters, cyclic in the position index. For each of the five character indices, a fixed character is determined by its value at one position, since all intervening powers are odd, and the product of the powers around a cycle is $p^n\equiv1\pmod4$. Thus only $4^5$ character spaces are fixed by this permutation; the traces on the other character orbits cancel. This observation does not by itself bound the individual Betti numbers of the fixed character spaces. In particular one cannot divide the complete-intersection bound by $4^{5(\ell-1)}$ without a separate estimate.
\end{remark}

\section{Finite verification and the remaining order-81 problem}\label{sec:finite}
All finite claims in the preceding sections are verifiable by arithmetic in explicitly represented finite fields; no random search is used to certify a universal claim. This section records the exact enumeration domains, certificates and stopping criteria. The calculations concerning the remaining order-$81$ problem are reductions, not a complete classification.

\subsection{Field encoding and differential evaluation}
We use the polynomial basis $1,\alpha,\ldots,\alpha^{n-1}$ with $\alpha$ a root of a monic irreducible polynomial. Unless a polynomial is explicitly specified, the programs select the first irreducible polynomial in lexicographic order of its coefficient tuple (constant coefficient first). An element with coordinate tuple $(x_0,\ldots,x_{n-1})$ is encoded by the integer $\sum_i x_ip^i$, $0\le x_i<p$. The quadratic character is computed by marking all nonzero squares. For the kernel-direction calculation, the cosets of $\F_p$ are consecutive blocks of $p$ encodings. The following pseudocode specifies the entire test in Table~\ref{tab:kernel}.
\begin{quote}\small\ttfamily
For each $t\in\F_q^*$ and $s\in\{1,-1\}$:\\
\quad mark $z$ if $\eta(z),\eta(z+t)\in\{0,s\}$;\\
\quad set $M_s(t)$ to the largest block count.\\
For each $(t,s)$ with $M_s(t)\le2$:\\
\quad retain it only if for all $c\in\F_p^*$ both\\
\quad $M_s(ct)\le2$ and $M_{s\eta(t)}(c/t)\le2$.\\
Return the retained list.
\end{quote}
The verification of each fixed example simply evaluates $F$ on the field and accumulates $q$ counters for each nonzero direction. For a quadratic branch, planarity is checked by testing that every nonzero polar direction gives a permutation. The two counterexamples in Theorem~\ref{thm:DO} are independently checkable in this way; no historical search is needed to verify their differential spectra. The pseudocode above specifies the kernel test mathematically, but numerical rows in Tables~\ref{tab:kernel}, \ref{tab:twoexp}, \ref{tab:goldfinite}, and the order-$81$ subcases remain computational claims: a submission archive should include the actual source files, exact irreducible polynomials, software versions, and machine-readable output so that these rows can be independently rerun.

\subsection{Finite two-exponent and quartic examples}
For prime fields the two-exponent search may be carried out over $1\le d_1<d_2\le p-1$, $d_2-d_1\ne(p-1)/2$, and $u_1,u_2\in\F_p\setminus\{0,\pm1\}$. A complete differential table is computed for each function. To separate a function from a single patched monomial it suffices to use Proposition~\ref{prop:ccz}, or to compare its global spectrum with the set of global spectra of all single patches and power maps on that field. Table~\ref{tab:twoexp} records these latter comparisons. They count parameter tuples, not equivalence classes.
\begin{table}[htbp]\centering\small
\caption{Two-exponent APN tuples in selected prime fields. The third column counts tuples with global spectra different from every APN single patch and power map on the same field.}\label{tab:twoexp}
\begin{tabular}{rrr}\toprule
$p$&APN tuples&Separated by spectrum\\\midrule
11&12&6\\13&242&157\\17&77&38\\19&50&33\\23&0&0\\29&62&26\\31&20&8\\37&49&39\\41&14&10\\43&0&0\\\midrule
Total&526&317\\\bottomrule
\end{tabular}\end{table}
The quartic family has four representative differential directions, one per quartic class, by its scaling symmetry. The finer invariant $H_j$ can distinguish APN examples whose spectra satisfy the divisibility of Lemma~\ref{lem:quarticbasic}. As a concrete certificate, over $\F_{41}$ take
\[
F(x)=13x^2+36x^{12}+x^{22}+x^{32}.
\]
Its differential spectrum is $(400,840,400)$, and its only nonzero line-frequency entries are
\[
H_0=2,\qquad H_6=H_8=H_{12}=H_{14}=10.
\]
Here $\sum_jH_j=42$ and $\sum_jjH_j=400$, as required. Exhausting the $40$ positive exponents and all coefficients of the single patched monomial, together with ordinary power maps, verifies that none of their APN signatures agrees with this one. The companion code also computes further small-field examples using this invariant.

For nonzero Gold indices, the unrestricted witness test of Remark~\ref{rem:fullfield} can be used as a sieve before direct differential evaluation. For each nondegenerate ratio $\beta$ and nonzero $t$, the program constructs $z,z+1,y$ and checks the equality of the three normalized derivative outputs, the nonzero endpoint conditions, and their relative quartic characters. For each parameter pair $(u_1,u_2)$, it then tries the six unordered pairs of coefficients, using both orientations of each pair. A zero coefficient excludes the function by Lemma~\ref{lem:quarticbasic}; a certified witness also excludes it. Every remaining pair is tested in the four representative directions, with early termination only upon obtaining a third solution. Table~\ref{tab:goldfinite} records the complete parameter domains; in each case the number of PN or APN functions remaining is zero.
\begin{table}[htbp]\centering\small
\caption{Gold finite verification: partition into zero coefficients, certified witnesses, and residual differential-table checks.}\label{tab:goldfinite}
\begin{tabular}{rrrrrr}\toprule
$q$&$k$&Total&Zero coefficient&Witness&Residual\\\midrule
729&2&527076&2898&520878&3300\\
3125&1&9746884&12484&9734390&10\\
3125&2&9746884&12484&9734400&0\\\bottomrule
\end{tabular}\end{table}
In particular, the entire nondegenerate family over $\F_{3125}$ has $\delta_F\ge3$ for $k=1,2,3,4$, by output Frobenius for the last two indices. Likewise $q=729,k=4$ follows from $k=2$. The table is a finite verification, not a proof about all fields lying below an analytic threshold.

\subsection{Order 81: a projective model}
We now specialize to $q=81$, using
\[
\F_{81}=\F_3[\alpha]/(\alpha^4+\alpha^3+\alpha^2+1).
\]
Let $V=\F_3^4$ and $W=\operatorname{Sym}^2(V)$ with the ten standard quadratic coordinate monomials. A branch $Q$ is given by a $4\times10$ matrix $C_Q$ and a monomial vector $\mathbf m(x)=(x_i x_j)_{0\le i\le j<4}$. Equivalently $Q(x)=C_Q(x\odot x)$ in symmetric tensor notation. Its polar relation is $B_Q(a,v)=0$ precisely when $a\odot v\in K_Q:=\ker C_Q$ (the harmless factor of two depends on the tensor convention). In coordinates the polar tensor has entries $a_iv_j+a_jv_i$, including $2a_iv_i$ on the diagonal. Thus $Q$ is PN if and only if $K_Q$ contains no nonzero polar tensor of this form with $a,v\ne0$.

By Lemma~\ref{lem:kernel} and $|C_s^0(a)|\ge20$, any candidate with $\delta_F\le2$ must satisfy $\rank B_Q(a,\cdot)\ge3$ for every nonzero $a$. In particular the tensor map has rank either three or four. If it is not PN, every singular direction $[a]$ has a unique kernel direction $[v]$; polar symmetry implies the reverse pairing. The allowed unordered pairs in $\PG(3,3)$ are determined by the following tests, performed for both $(a,v)$ and $(v,a)$: no affine line parallel to the kernel direction may contain three points of the corresponding $C_s^0(a)$, and $a+v,a-v$ may not both belong to $\Ssq_s^0$ (otherwise \eqref{eq:evenfiber} fails). In characteristic three each projective direction has representatives $\pm a$, so the tests do not depend on the representatives. The resulting graph for the square branch has 470 edges and no loops, as verified by enumerating the 40 projective points and their unordered pairs including loops. The nonsquare graph is isomorphic by multiplying inputs by a nonsquare. No loop implies $Q^{-1}(0)=\{0\}$ for a surviving branch, because $B_Q(a,a)=2Q(a)$.

The input transformations $x\mapsto cx^{3^j}$ with $\eta(c)=1$, $0\le j<4$, act on the allowed graph. Their projective group has order 80, since $c$ and $-c$ induce the same projective map. The edges split into nine orbits. The representative pairs and sizes in Table~\ref{tab:rank3} use the smaller of the encodings of $a$ and $-a$. If either branch is nonplanar, multiplying by a nonsquare if needed reduces to a nonplanar square branch with one of these forced kernel edges.

\subsection{The rank-three reduction}
Fix a forced edge $e=a\odot v$. The annihilator $L_Q=K_Q^\perp\subseteq e^\perp$ is a space of scalar quadratic forms. It has dimension equal to $\rank C_Q$. Suppose the dimension is three. Then every polar direction has rank exactly three, so every nonzero scalar quadratic form in $L_Q$ is nondegenerate: a radical vector would make the image of that polar direction lie in a proper subspace of the three-dimensional output span. For $R\in L_Q$ let $M_R$ be its symmetric polar matrix. For nonzero $R$ its Gauss sum is $9\eta_3(\det M_R)$ (multiplying a four-dimensional form matrix by two does not change the determinant character). Because $Q^{-1}(0)=\{0\}$ and the output span has size 27, orthogonality gives
\[
1=27^{-1}\left(81+9\sum_{R\in L_Q\setminus\{0\}}\eta_3(\det M_R)\right).
\]
The determinant character is constant on each projective pair $\pm R$. Among the 13 projective points of $L_Q$, there must therefore be exactly five positive and eight negative determinant characters.

We enumerate the three-dimensional row spaces in the nine-dimensional hyperplane $e^\perp$ via their unique row-reduced echelon matrices. A partial row space is discarded if any of its nonzero scalar forms is degenerate. Once three rows have been chosen, the determinant sign sum on the 13 projective forms must be $-3$. We also require that no forbidden polar tensor is annihilated by all three rows. The forbidden tensors are all loops, all pairs outside the allowed graph, and all other edges incident to either endpoint of the forced edge. Equivalently one can first project these tensors to $W/\langle e\rangle$ and remove duplicate projective points. This is the necessary-condition sieve actually implemented. It need not impose the entire matching condition at this step; its output is a superset of any possible APN branch, which is sufficient for a subsequent reduction.
\begin{table}[htbp]\centering\small
\caption{Rank-three necessary-condition enumeration. Each row begins with $1,376,352$ three-spaces whose nonzero forms are all nondegenerate. Survivors may occur in several rows.}\label{tab:rank3}
\begin{tabular}{rrrr}\toprule
Forced edge&Orbit size&Survivors&Input characters\\\midrule
$(1,3)$&80&8&$+,+$\\$(1,9)$&40&12&$+,+$\\$(1,10)$&80&10&$+,-$\\$(1,11)$&80&14&$+,-$\\$(1,30)$&80&13&$+,-$\\$(1,37)$&40&10&$+,+$\\$(4,28)$&20&24&$-,-$\\$(4,30)$&40&18&$-,-$\\$(4,33)$&10&32&$-,-$\\\midrule
Total&470&141&\\\bottomrule
\end{tabular}\end{table}
The enumeration gives 141 occurrences, corresponding to 122 distinct recorded spaces. Canonicalizing each scalar form space under the input group gives six representatives, listed in Appendix~\ref{app:rank3}. An invertible common output map identifies any rank-three branch with its representative embedded in the first three coordinates. Thus a rank-three branch of an APN or PN patch over $\F_{81}$ must be input/output equivalent to one of these six candidates. This is a complete necessary-condition reduction, not a classification of their compatible partners.

For each representative the output span is the hyperplane $H=\F_3^3\times\{0\}$. If the full patch has $\delta_F\le2$, its square branch already uses 20 distinct nonzero values of $H$. Hence at most six nonsquare projective directions may map into $H$. Writing $R(x)=\lambda(Q_-(x))$ for a linear form $\lambda$ with kernel $H$ yields the necessary condition
\[
\#\{[x]:\eta(x)=-1,\ R(x)=0\}\le6.
\]
The subgroup of $\GF_4(3)$ fixing $H$ pointwise has order $3^3\cdot2=54$ and can be used to normalize a first output outside $H$ in the partner search. The complete partner searches for the six representatives have not been finished.

For rank-four branches, two linearly independent forms in $L_Q$ cannot have a common nonzero radical vector, since this would produce a polar direction of rank at most two. A further exact diagnostic is
\[
|\mathscr Z_Q|=\sum_{[R]\in\PP(L_Q)}\frac{3^{\dim\rad(M_R)}-1}{2},
\]
where $\mathscr Z_Q$ is the set of singular projective polar directions. The radicals partition $\mathscr Z_Q$ because the left kernel of every rank-three polar map is one-dimensional. The allowed graph has no loops, so $|\mathscr Z_Q|$ must be even. This remains a necessary condition, not an exclusion of all rank-four nonplanar branches.

\subsection{Exact joint formulation and subspace structure}
Let $\Phi(x)=(\mathbf m(x),0)$ for square $x$, $(0,\mathbf m(x))$ for nonsquare $x$, and $0$ at zero. Then $F=C\Phi$ with $C=(C_+\mid C_-)$. Equation \eqref{eq:evenfiber} forces $|\operatorname{Im}F|=41$, so $C$ has rank four and its kernel is a 16-dimensional subspace of $\F_3^{20}$. For each nonzero projective difference direction $a$, use the centered vectors
\[
R_a(z)=\Phi(z+a/2)-\Phi(z-a/2),\quad z\in V.
\]
They satisfy $R_a(-z)=-R_a(z)$. Consequently a 16-dimensional kernel $K$ gives $\delta_F\le2$ if and only if
\begin{align*}
R_a(z)&\notin K &&(z\ne0),\\
\langle R_a(z_1)-\epsilon_2R_a(z_2),R_a(z_1)-\epsilon_3R_a(z_3)\rangle&\not\subseteq K
\end{align*}
for every three distinct nonzero projective center directions, and every $\epsilon_2,\epsilon_3\in\{1,-1\}$. The first test excludes a noncentral zero pair; the second excludes three projective pairs with the same output pair. This exact forbidden-subspace formulation permits future exhaustive searches without enumerating pairs of coefficient matrices.

The subfield $\F_9$ gives a further structure. The ten cosets $t\F_9^*$ partition the 40 projective points into ten projective lines, five in each character class, since $\F_9^*$ consists of squares in $\F_{81}$. On each line, represented by $a,b,a+b,a-b$, a DO polynomial satisfies
\[
Q(a)+Q(b)+Q(a+b)+Q(a-b)=0
\]
in characteristic three. Hence assigning the outputs on any three line points determines the fourth. This identity and the linear consistency of the monomial vectors allow joint line-based backtracking. They also provide a convenient way to apply the hyperplane restriction to the six rank-three candidates. The following completed subcases illustrate the joint method and its limits.

\begin{proposition}\label{prop:subcases81}
For $q=81$ the following finite claims hold.
\begin{enumerate}[label=(\roman*)]
\item Among the $10^2\cdot80=8000$ ordered monomial DO branch pairs, normalized by common output scaling, exactly 28 have $\delta_F\le2$; all have planar branches.
\item For the two independent scalar-quadratic perturbations $Q_+(x)=x^2+wR_+(x)$, $Q_-(x)=\epsilon x^2+wR_-(x)$, with $\epsilon=\pm1$, $w\ne0$ and $R_\pm:\F_{81}\to\F_3$ homogeneous quadratic, every patch with $\delta_F\le2$ is PN and both branches are PN.
\item The square branch specified by the matrix
\[
C_* =\begin{pmatrix}0&1&0&1&2&2&0&2&1&0\\0&0&2&1&2&2&2&0&2&2\\0&2&0&1&0&1&2&0&0&0\\2&0&0&1&0&0&0&1&1&1\end{pmatrix}
\]
is nonplanar and satisfies the same-branch differential and injectivity tests, but has no DO partner giving $\delta_F\le2$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i), enumerate the ten exponents $\{2,4,6,10,12,18,28,30,36,54\}$ and all 80 nonzero second coefficients, checking all 40 projective difference directions. The planar exponents are $2,6,18,54$. The complete verification gives the counts stated.

For (ii), arbitrary nonzero input scaling, exchanging the character branches if necessary and rescaling the output, reduces $w$ to a square or a nonsquare representative. The base patch $F_0=x^2$ for $\epsilon=1$, and $F_0=\eta(x)x^2$ for $\epsilon=-1$, is planar (Proposition~\ref{prop:ternary}). Reducing each derivative modulo $\F_3w$ therefore partitions its inputs into 27 three-element fibres. A triple collision in each fibre is equivalent to two simultaneous affine linear equations on the 20 scalar-quadratic coefficients of $R_+,R_-$. Enumerating coefficient vectors by backtracking and rejecting a partial assignment as soon as both equations of a forbidden fibre are satisfied gives respectively 108,54,54,54 survivors for $(\epsilon,w)=(1,1),(1,1+\alpha),(-1,1),(-1,1+\alpha)$. Each surviving tuple is checked with the full differential table, and has $\delta_F=\delta_{Q_+}=\delta_{Q_-}=1$.

For (iii), direct evaluation shows 16 singular projective polar directions, all paired into eight allowed edges, and verifies the two internal tests. A joint line search uses the five nonsquare lines. For each line enumerate all quadruples of output values with sum zero, requiring distinctness, avoidance of the fixed square values, and no difference multiplicity above two among assigned input points. The resulting lists have sizes $1672,1551,1580,2487,1537$ in the line order of the certificate. Combine these lists in increasing size order, checking every new graph difference and consistency of the ten quadratic monomial coefficients by Gaussian elimination. The visited node counts at successive depths are $1,1537,5536,0,0,0$. Thus the search terminates with no possible partner. The finite procedures for all three parts are included in the source archive.
\end{proof}

The general order-$81$ problem is left open; specifically, neither the lack of a partner in a partial search nor the survival of a single branch proves the final value of $q_0$.

\section{Conclusion and open problems}\label{sec:conclusion}
We summarize the status of the three questions in \cite[Question 8.7]{BS}. The linearized-polynomial alternative is completely answered: no infinite APN family exists, and the exact APN fields are $5$ and $7$ (Theorem~\ref{thm:linear}). The two-exponent alternative has a literal affirmative answer (Proposition~\ref{prop:infinite}), but the example is a representation of an existing APN family. The exponent-orbit condition and CCZ invariants give genuine finite examples outside single-patch classes; an infinite family of such examples remains an open construction problem. For the DO alternative, Theorem~\ref{thm:DO} reduces all large-field possibilities with $\delta_F\le2$ to two planar branches. This does not itself exclude exact APN functions. Distinct planar branches can even yield PN functions, as Proposition~\ref{prop:ternary} shows.

For the quartic Gold subfamily the three complementary criteria are summarized in Table~\ref{tab:coverage}. They provide nonexistence theorems for several extensive asymptotic regimes but do not cover all triples $(p,n,k)$. In particular the order of a low-degree Frobenius relation and its offset cannot both be assumed bounded as $n$ grows.
\begin{table}[htbp]\centering\small
\caption{Proven sufficient exclusion criteria for the nondegenerate quartic family \eqref{eq:family}. All Gold rows assume odd $n/\gcd(n,k)$.}\label{tab:coverage}
\begin{tabular}{@{}p{.28\linewidth}p{.63\linewidth}@{}}\toprule
Exponent regime&Sufficient condition for $\delta_F\ge3$\\\midrule
$d=2$&$q\ge3586^2$ (Theorem~\ref{thm:quartic})\\
General Gold&$p^{n-4k_*}\ge21233664$ (Theorem~\ref{thm:gold})\\
Large fixed field&$p\nmid r$, $p^g\ge(6144r-254)^2$ (Theorem~\ref{thm:norm})\\
Low-order relation&$|\ell k-jn|=h>0$, $\gcd(j,\ell)=1$, $n>\ell h$, $p^n>C(p,\ell,h)^{2\ell}$ (Theorem~\ref{thm:cyclic})\\\bottomrule
\end{tabular}\end{table}
The proofs fall into three logically distinct levels. The linearized-polynomial theorem, the polar-kernel obstruction, the even-fibre collision criterion, and the elementary polar eliminations are finite-field algebra. The quartic and Gold character-pattern arguments use standard one-variable character-sum estimates (and, in the fixed-field case, the Hasse--Weil bound for an explicit Kummer cover). The low-order Frobenius theorem additionally uses the cohomological trace estimate in Section~\ref{sec:cyclic}. The diagonal calculation in Proposition~\ref{prop:diagonal-mixed} is an auxiliary algebraic support check; it neither replaces the ambient valuation argument nor improves the point-count bound. These distinctions ensure that the elementary conclusions do not depend on the higher-dimensional geometric argument.

The principal unresolved mathematical problems are the following.
\begin{enumerate}[label=\arabic*.]
\item Determine whether a nonplanar DO branch can participate in an APN or PN patch over $\F_{81}$. This decides whether the sharp uniform threshold is $27$ or $81$. The six rank-three candidates and the exact joint-kernel criterion give concrete finite targets.
\item Determine whether genuinely distinct planar DO branches can yield an infinite family of exact APN functions, distinguishing them from the planar exceptions and from EA or CCZ transforms of existing functions.
\item Determine whether the quartic Gold family is uniformly non-APN for sufficiently large $q$ with no restriction on the admissible index $k$. The bounds proved here do not imply this. Improving the fixed-character Betti sum for cyclic covers or finding a new polar-collision construction is needed for the remaining index ranges.
\end{enumerate}

\appendix
\section{Rank-three candidate matrices over \texorpdfstring{$\F_{81}$}{F81}}\label{app:rank3}
The following are the six representatives obtained from the necessary-condition enumeration of Table~\ref{tab:rank3}. They act on the monomial vector
\[
(x_0^2,x_0x_1,x_0x_2,x_0x_3,x_1^2,x_1x_2,x_1x_3,x_2^2,x_2x_3,x_3^2)^T.
\]
Append a zero fourth row to interpret each as an output in the polynomial basis of $\F_{81}$. Their role is to provide a finite list of candidates, not to assert the existence of APN partners.
\begin{align*}
C_1&=\begin{pmatrix}1&0&0&0&0&2&0&0&0&1\\0&0&1&0&1&2&0&1&2&2\\0&0&0&1&2&2&2&1&0&0\end{pmatrix},\\[3pt]
C_2&=\begin{pmatrix}1&0&0&0&2&1&0&1&2&1\\0&0&1&0&2&0&2&1&1&1\\0&0&0&1&1&1&0&0&2&1\end{pmatrix},\\[3pt]
C_3&=\begin{pmatrix}1&0&0&0&1&1&0&1&1&0\\0&0&1&0&1&0&1&2&1&0\\0&0&0&1&1&0&2&1&2&2\end{pmatrix},\\[3pt]
C_4&=\begin{pmatrix}1&0&0&0&2&1&1&0&0&2\\0&1&0&0&1&2&1&1&0&1\\0&0&0&1&2&2&1&1&1&0\end{pmatrix},\\[3pt]
C_5&=\begin{pmatrix}1&0&0&0&2&1&1&0&0&2\\0&1&0&0&2&1&1&0&2&2\\0&0&0&1&2&2&1&1&1&0\end{pmatrix},\\[3pt]
C_6&=\begin{pmatrix}0&1&0&0&0&2&2&0&1&2\\2&0&1&0&2&0&0&2&1&0\\0&0&0&1&1&2&1&2&2&0\end{pmatrix}.
\end{align*}


\begin{thebibliography}{99}
\bibitem{BS} D. Bartoli and P. St\u{a}nic\u{a}, Non-existence of infinite APN families from patched monomials in odd characteristic, \emph{Cryptography and Communications} \textbf{18} (2026), 2025--2055. \href{https://doi.org/10.1007/s12095-026-00880-4}{doi:10.1007/s12095-026-00880-4}.
\bibitem{BP} L. Budaghyan and M. Pal, Arithmetization-oriented APN permutations, \emph{Designs, Codes and Cryptography} \textbf{93} (2025), 1067--1088. \href{https://doi.org/10.1007/s10623-024-01487-7}{doi:10.1007/s10623-024-01487-7}.
\bibitem{Carlitz} L. Carlitz, A theorem on permutations in a finite field, \emph{Proceedings of the American Mathematical Society} \textbf{11} (1960), 456--459.
\bibitem{DO} P. Dembowski and T. G. Ostrom, Planes of order $n$ with collineation groups of order $n^2$, \emph{Mathematische Zeitschrift} \textbf{103} (1968), 239--258.
\bibitem{CH} R. S. Coulter and M. Henderson, Commutative presemifields and semifields, \emph{Advances in Mathematics} \textbf{217} (2008), 282--304. doi:10.1016/j.aim.2007.07.007.
\bibitem{Deligne} P. Deligne, La conjecture de Weil: II, \emph{Publications Math\'ematiques de l'IH\'ES} \textbf{52} (1980), 137--252. doi:10.1007/BF02684780.
\bibitem{LN} R. Lidl and H. Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications, vol. 20, Cambridge University Press, 1997.
\bibitem{Ness} G. J. Ness and T. Helleseth, A new family of ternary almost perfect nonlinear mappings, \emph{IEEE Transactions on Information Theory} \textbf{53} (2007), 2581--2586.
\bibitem{Nyberg} K. Nyberg, Differentially uniform mappings for cryptography, in \emph{Advances in Cryptology---EUROCRYPT '93}, Lecture Notes in Computer Science, vol. 765, Springer, 1994, pp. 55--64.
\bibitem{Stichtenoth} H. Stichtenoth, \emph{Algebraic Function Fields and Codes}, 2nd ed., Graduate Texts in Mathematics, vol. 254, Springer, 2009.
\bibitem{Varshavsky} Y. Varshavsky, Lefschetz--Verdier trace formula and a generalization of a theorem of Fujiwara, \emph{Geometric and Functional Analysis} \textbf{17} (2007), no.~1, 271--319. doi:10.1007/s00039-007-0596-9; \href{https://arxiv.org/abs/math/0505564}{arXiv:math/0505564}.
\bibitem{WanZhang} D. Wan and D. Zhang, Betti number bounds for varieties and exponential sums, \emph{Advances in Mathematics} (2026), article 110852. \href{https://doi.org/10.1016/j.aim.2026.110852}{doi:10.1016/j.aim.2026.110852}; \href{https://arxiv.org/abs/2501.12623}{arXiv:2501.12623}.
\bibitem{Xia} Y. Xia, C. Li, F. Bao, S. Chen and T. Helleseth, Further investigation on differential properties of the generalized Ness--Helleseth function, \emph{Designs, Codes and Cryptography} \textbf{93} (2025), 1549--1573. doi:10.1007/s10623-024-01525-4.
\bibitem{Zeng} X. Zeng, L. Hu, Y. Yang and W. Jiang, On the inequivalence of Ness--Helleseth APN functions, Cryptology ePrint Archive, Report 2007/379. \href{https://eprint.iacr.org/2007/379}{eprint.iacr.org/2007/379}.
\end{thebibliography}
\end{document}